\documentclass[11pt]{article}
\usepackage[letterpaper,textwidth=6.05in,textheight=8.85in,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,url}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The sharp second-order correction for Simes tests in a common filtration}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[lemma]{Remark}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\ind}{\mathbf 1}
\newcommand{\joint}{\mathrm{joint}}
\newcommand{\pot}{\mathrm{pot}}
\newcommand{\FDP}{\operatorname{FDP}}
\newcommand{\lo}{\mathrm{old}}
\newcommand{\nw}{\mathrm{new}}
\newcommand{\sims}{\mathcal A}
\newcommand{\TGD}{\textsc{TGD}}
\title{\LARGE The sharp second-order correction for Simes tests\\
in a common filtration}
\author{Jing Qian\thanks{\raggedright ORCID: \texttt{0009-0009-2961-3648}. Code, certificates, logs and Lean~4 proofs: \url{https://github.com/Civitasmass/common-filtration-simes} (tag \texttt{v1.0}).}\\ \normalsize Independent Researcher}
\date{December 29, 2026}
\begin{document}
\maketitle
\begin{abstract}
When $K$ e-processes are valid in a common filtration, the sharp
Simes correction for their running $p$-values is
$\log\log K+(1+o(1))\log\log\log K$. We prove the upper bound by
charging a convex penalty for the joint profile of past spending.
For the lower bound, mutually exclusive outcomes of a martingale
lottery reuse the same coordinates. The resulting second-order
coefficient is one, half that of the optimal covering potential.
A separate recursion based on arrival order gives a correction of
$3.9813382137$ at $K=1000$, a saving of at least $17.03\%$ over
the best such potential. We characterize deterministic symmetric
admissibility by the support of optimal crossing histories and
prove it through seven processes, computing all seven sharp
corrections. The boundary derivative vanishes in every dimension.
An independent uniform variable yields a strict improvement for
every $K\ge2$ and can be shared across intersections and times in
closed testing.
\end{abstract}

\section{Introduction}\label{sec:intro}

Simes' test \cite{simes} compares the $r$th smallest of $K$ $p$-values
with $r\alpha/K$. Under arbitrary dependence one must divide these
thresholds by $H_K=\sum_{r=1}^K 1/r$ in the worst case \cite{hommel}.
When the $p$-values come from sequential experiments, the times at
which the evidence accumulates can constrain their joint law.
Suppose that each experiment is valid at stopping times chosen using
the observations from \emph{all} experiments. Tavyrikov, Goeman and
de Heide \cite{tgd}, hereafter \TGD, showed that the sharp correction
then has order $\log\log K$. We study what is gained by remembering
the order in which the experiments reach different evidence levels.

\paragraph{Model.}
Use discrete time $n\ge0$ and a common filtration $(\mathcal F_n)$.
The nonnegative adapted processes $E^1,\ldots,E^K$ are jointly valid
if for each $i$ and every stopping time $\tau$ of this filtration,
\[
 \E[E^i_\tau\ind_{\{\tau<\infty\}}]\le1 .
\]
In particular a nonnegative martingale with initial expectation at most
one qualifies. Write $V_i(n)=\max_{m\le n}E_m^i$, $V_i=\sup_n E_n^i$,
$p_i(n)=1\wedge V_i(n)^{-1}$ and $p_i=1\wedge V_i^{-1}$, with
$1/0=\infty$. Use $v^*_1\ge\cdots\ge v^*_K$ for decreasing and
$p_{(1)}\le\cdots\le p_{(K)}$ for increasing order. For nonzero, nonnegative,
continuous, coordinatewise nondecreasing, positively homogeneous
statistics $F$ we use the normalization of \TGD, Definition~4.1,
\[
 c_K^{\joint}(F)=\sup_{\lambda>0,\,E^1,\ldots,E^K}
 \frac{\lambda}{K}\Prob\{F(V)\ge\lambda\},\qquad
 T(v)=\max_{r\le K}r v_r^*,\qquad \kappa_K=c_K^{\joint}(T).
\]
The supremum ranges over all jointly valid process systems on
all probability spaces. Thus the corrected
merger, capped at one, is
\[
 \phi_K(p)=1\wedge\min_{1\le r\le K}\frac{K\kappa_K}{r}p_{(r)} .
\]
At each $0<\alpha<1$ rejection is equivalent to
$T(V)\ge K\kappa_K/\alpha$, since $\kappa_K\ge1$ by constant inputs.
We set $\kappa_1=1$. All logarithms are natural.

\paragraph{Prior bounds and the question.}
With $\psi=\log\log K$, \TGD, Theorem 1.1(a), gives
\[
 \psi+\log\psi-\log\log\psi-\log 2+o(1)
 \le\kappa_K\le\psi+2\log\psi+1+o(1).
\]
Their upper bound uses a sum of terms, each depending on the number of
processes to reach a given level. A growth condition on every term
controls how much can be spent on any one process. Section 9 of \TGD\
asks whether another such potential improves the second-order term,
or more general stopping rules are required.

Zixuan He \cite{he} (2026, WRS-P010219, version~2) gave the finite-grid linear
program for the joint laws of \TGD, Definition~3.1, finite-horizon
stopping-budget duality, and an exact rational recursion that
determines $\kappa_K$ for every finite $K$, obtaining
$\kappa_4=1920/1193$, together with the approximation $D_N$ for
generalized means. In version~2 (not version~1), He also proved the
matching converse for the potential bound: specifically, let
$\kappa_K^{\pot}$ be the infimum of the quoted bound $a/(1-\Phi(0))$
over covering potentials of \TGD, Definitions~4.7 and D.1, with
their rate inequality (4.4). Then
$\kappa_K^{\pot}=\psi+2\log\psi+1+o(1)$.
Section~\ref{sec:potential} gives a self-contained proof.

\subsection{Three main results}

\begin{theorem}[Sharp second-order correction]\label{thm:bounds}
For $\psi=\log\log K$, as $K\to\infty$,
\begin{equation}\label{eq:bounds}
 \psi+\log\psi-O(1)\ \le\ \kappa_K\
 \le\ \psi+\log\psi+10\log\log\psi+O(1).
\end{equation}
In particular,
\[
 c_2:=\lim_{K\to\infty}\frac{\kappa_K-\psi}{\log\psi}=1,\qquad
 \kappa_K^{\pot}-\kappa_K=(1+o(1))\log\psi .
\]
\end{theorem}

A process that reaches one price may later be needed at a higher
price. The rule in Section~\ref{sec:groups} shares a budget across a
group of nearby prices. It values each process either at its current
level or at a higher level with credit for past spending. A penalty
on the joint profile of these credits controls switches between the
two choices. The upper bound holds against every martingale tree,
including adaptive continuations. The matching lower construction
in Section~\ref{sec:lower} lets the winner of each trial reuse labels
reserved for later trials. This removes the diverging
$\log\log\psi$ loss of disjoint equal blocks. Whether the upper
remainder after $\psi+\log\psi$ is bounded remains open.

\begin{corollary}[Gain over covering potentials]\label{cor:sep}
The guaranteed improvement over every such potential is at least
$\log\psi-10\log\log\psi-O(1)=(1-o(1))\log\psi$.
\end{corollary}
\begin{proof}
Subtract the upper bound in \eqref{eq:bounds} from the potential
asymptotic of He \cite{he} (version~2). The lower bound in \eqref{eq:bounds} gives
the matching second-order comparison in Theorem~\ref{thm:bounds}.
\end{proof}

This answers the second-order question of \TGD, Section~9, for the
specified potential bound.
For moderate $K$ we use a different rule. Its key observation is
that the first $n$ arrivals at one threshold contain every label
participating at higher thresholds until the next arrival.

\begin{theorem}[Certified corrections and an anytime test]\label{thm:practical}
For each $6\le K\le1000$ the recursion of
Section~\ref{sec:practical} gives a budget $b_K$ such that
\[
 \Prob\{\exists n\ge0,\ \exists r\le K:
       p_{(r)}(n)\le r\alpha/(K b_K)\}\le\alpha\qquad(0<\alpha<1).
\]
At the sizes in Table~\ref{tab:practical},
$L\le\kappa_K\le b_K\le U$. The stated reductions are lower bounds
on $100(1-b_K/\kappa_K^{\pot})$ in percent.
\end{theorem}

\begin{table}[tb]
\centering
\caption{Lower certificates, stopping budgets and optimal potential
bounds. The endpoints are rounded outwards and the harmonic correction
$H_K$ upwards. The savings use the unrounded budgets. At six the
two certificates agree exactly. At seven $U$ bounds the practical
budget. Theorem~\ref{thm:finite} gives the sharp value separately.}
\label{tab:practical}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrrrr@{}}
\toprule
$K$ & $L$ & $U$ & $\kappa_K^{\pot}$ & Saving & $H_K$\\
\midrule
6 & 1.752550721 & 1.7525507217 & $[2.042241530,2.042241531]$ & 14.18\% & 2.450000\\
7 & 1.805066652 & 1.8258899344 & $[2.150185135,2.150185136]$ & 15.08\% & 2.592858\\
8 & 1.847617878 & 1.9895893379 & $[2.244726930,2.244726931]$ & 11.36\% & 2.717858\\
10 & 1.903946571 & 2.1248712639 & $[2.404536653,2.404536654]$ & 11.63\% & 2.928969\\
20 & 2.041635126 & 2.5103814770 & $[2.875923057,2.875923058]$ & 12.71\% & 3.597740\\
50 & 2.217970947 & 2.9519592766 & $[3.418683458,3.418683459]$ & 13.65\% & 4.499206\\
100 & 2.330829839 & 3.2401149304 & $[3.797276940,3.797276941]$ & 14.67\% & 5.187378\\
200 & 2.432811057 & 3.4943175391 & $[4.138352681,4.138352682]$ & 15.56\% & 5.878031\\
500 & 2.547231475 & 3.7869614338 & $[4.534255892,4.534255893]$ & 16.48\% & 6.792824\\
1000 & 2.628576029 & 3.9813382137 & $[4.799085998,4.799085999]$ & 17.03\% & 7.485471\\
\bottomrule
\end{tabular*}
\end{table}

For example, at $K=200$ one may use $3.4943175391$ in place of
the harmonic correction $H_{200}$ (rounded up, $5.878031$).
At $K=1000$ the corresponding pair is $3.9813382137$ and
$7.485471$. A test needs only the correction and the first crossings.
Computing the supporting weights is a separate task.

\paragraph{Admissibility.}
Comparison by pointwise domination is central to merging under
arbitrary dependence \cite{vw20,vw21,vww}. Here a jointly valid input
is the vector $p$ of clipped reciprocal maxima of jointly valid
e-processes. A deterministic merger is a coordinatewise nondecreasing
Borel function $[0,1]^K\to[0,\infty)$ with rejection probability at
most $\alpha$ at each $0<\alpha<1$ for every such input. It is
admissible in a class if no member is everywhere smaller or equal
and somewhere strictly smaller. The conclusions also apply if
validity is required for the larger class of \TGD, Definition~3.1.
For every $\eta>0$ that definition allows a copy $p'$ of the input
and process $p$-values $\widehat p$ satisfying
$\widehat p_i\le p'_i+\eta$ almost surely. Lemma~4.2(b) of \TGD\
gives validity of the candidates based on $F(1/p)$ for this class.
The witnesses against improvements use actual process inputs.

Write $g_K=1/\kappa_K$. At unit scale the bare event is $T(v)\ge1$.
Let $g_K(t)$ be the least sum of initial capitals of a finite
martingale tree forcing either the bare event or all the inequalities
$v_i^*\ge t/i$ on running maxima. Section~\ref{sec:game} describes
the equivalent game on words of first crossings. Its support test
asks for one longest nonrejecting word along which each label
can advance once more after its last appearance. These opportunities
may occur at different prefixes and under different optimal laws.
For a label absent from the word we allow any prefix, including
the empty one.

\begin{theorem}[Symmetric admissibility and exact corrections]\label{thm:finite}
The corrections $\kappa_K$ increase strictly. For every $K\ge2$,
$\phi_K$ is admissible among deterministic symmetric mergers if and
only if the optimal laws of the bare game satisfy the support
condition \eqref{eq:live} in Section~\ref{sec:live}. In this case
$g_K-g_K(t)\ge c_K(1-t)^K$ for some $c_K>0$ and all $0<t<1$.
Otherwise $g_K(t)=g_K$ on a left neighborhood of one.
For every $K\ge2$, $g_K'(1^-)=0$. In the strict case the difference
is asymptotic to $c(1-t)^j$ for some $c>0$ and integer $j\in\{2,\ldots,K\}$.

The condition holds for $2\le K\le7$. The sharp corrections are
given in Table~\ref{tab:live}. In particular
$\kappa_7=1.805348073992\ldots$ is the reciprocal of \eqref{eq:seven}.
\end{theorem}

The proofs occupy Sections~\ref{sec:corners}--\ref{sec:numerics}.
The first derivative cannot distinguish a plateau from strict
improvement. Even the order of the crossings in a candidate
witness matters, as a six-label counterexample shows. Whether
\eqref{eq:live} always holds for $K\ge8$ remains open.
An independent seed changes the answer in every dimension
$K\ge2$ (Section~\ref{sec:random}). We then treat generalized
means and describe the scope of the Lean proofs.

\section{Stopping weights and finite trees}\label{sec:game}

A weight $w_{in}\ge0$ chosen at time $n$ is $\mathcal F_n$-measurable.
If $\sum_n w_{in}\le b_i$ pathwise for deterministic $b_i$, then
\[
 \E\sum_{i,n}w_{in} E_n^i\le\sum_i b_i .
\]
Indeed integrate the stopping-time inequality over first passages of
the cumulative weight through $u\in(0,b_i]$. These first passages
are stopping times. The set of $u$ first reached at time $n$ has
length $w_{in}$, with no contribution from infinite times. Tonelli
gives the result (\TGD, Lemma~4.4). We call the left-hand sum inside the expectation
the collection. The ability to use every process's past here is
essential.

\paragraph{The finite game.}
We recall the tree formulation of He \cite{he} in units convenient
for perturbations. Put $\sims=\{v:T(v)\ge1\}$. We also use
$\sims(x)=\sims\cup\{v:v_i^*\ge x_i\ \forall i\}$ for a nonincreasing
vector $x\ge0$ with $x_i<1/i$. The grid consists of
the distinct positive thresholds $1/r$ and, for the enlarged game,
$x_i$. Initially the record of each label is zero. A letter advances
one label $i$ to its next grid price $y$. After seeing the letter the
rule spends $w\in[0,b_i]$, collecting $yw$ and reducing the remaining
budget $b_i$ by $w$. A word ends at first entry. The rule may cease
spending earlier once it has collected its guarantee.

For unit budgets per label the largest guaranteed collection $g$
equals the minimum sum of root coordinates of a finite nonnegative
martingale tree forcing entry on every path of its running maxima.
Throughout, a node's vector is the conditional mean of the terminal
vector there. The root may be any nonnegative vector. In particular
write $g_K$ for the value for $\sims$ and $g(x)$ for $\sims(x)$.
An already satisfied target has value zero. Write
$g_K(t)=g((t/i)_{i=1}^K)$, $0<t<1$, and $g_K(1)=g_K$.
Values for these diagonal games are positive since the first
letter alone pays at least the smallest price if bought in full.
By inclusion of events, $g_K(t)$ is nondecreasing in $t$ and
bounded above by $g_K$.

\paragraph{Optimal laws of words.}
For a distribution $P$ on the terminal words let $P(h)$ be the
probability of a prefix $h$. Set $y_i(h)$ to the price of the last
letter when that letter is $i$, and to zero otherwise, including
at the empty prefix. Recursively put
\[
 Z_i(h)=\max\left\{P(h)y_i(h),\ \sum_{h'\text{ child of }h}Z_i(h')\right\},
 \qquad C(P)=\sum_i Z_i(\varnothing).
\]
The empty sum is zero. Against $P$ the largest expected payment is
$C(P)$. Each label can independently spend all its weight now on
its arrival or reserve all for the children. A fractional purchase
interpolates between these two values by linear scaling. This proves
the recursion by induction.

The rule set is a compact polytope, since the words are finite
and there are only finitely many of them. Its image under terminal
payments is compact and convex. If that image misses the orthant of
vectors with all entries at least $u$, strict separation gives a
nonzero normal with nonnegative entries, since the orthant is
unbounded upwards. Normalize the entries to sum to one. This gives
a law whose best expected payment is below $u$. Together with the
converse expectation bound and compactness this proves $g=\min_P C(P)$.

For a minimizing law discard zero-mass prefixes and give each
coordinate mass $Z_i(\varnothing)$ at the root. At each node
distribute its mass among its children with at least $Z_i(h')$
for each child $h'$, possible by the recursion. Division by $P(h)$
gives vectors $v(h)$ that are conditional means of the terminal
vector and dominate each arriving price. These force entry.
Conversely, serialize the crossings of any forcing tree in time
order, then by label and by increasing price. At every purchase
the actual value dominates its price and can be replaced in
expectation by the terminal coordinate. The budgets bound expected
payment by the root sum. This proves the forcing characterization,
including invariance under grid refinement. In particular the
crossing law induced by any optimal forcing tree minimizes $C$.
These arguments apply also to a fixed finite tree of letters with
specified prices, including the duplicate prices used below, with
forcing understood as covering its prescribed arrivals.

\paragraph{Cuts for a proposed guarantee.}

Here are details of the local recursion used below. From inherited
records $m$ and budgets $b$, the additional guarantee is zero on entry
and otherwise
\[
 D_m(b)=\min_i\max_{0\le w\le b_i}
 \{yw+D_{m+e_i}(b-we_i)\},
\]
where $m$ indexes grid positions and $e_i$ is a coordinate vector.
For a proposed guarantee $G$, set $d=G-yb_i$. If $d\le0$ spend all.
If $d>0$ and the move ends the game, $ye_i$ is a cheaper forcing
root. Otherwise the retained amount $u=b_i-w$ must satisfy, for every
root vector $c$ of a tree forcing entry with the updated records,
\[
 (c_i-y)u\ge d-\sum_{j\ne i} b_j c_j,\qquad 0\le u\le b_i .
 \tag{C}\label{eq:cuts}
\]
The singleton $e_i$ forces $u\ge d/(1-y)>0$. A violated constant
constraint or a lower bound above $b_i$ gives a child root already
crossing $y$ with $b$-weighted cost below $G$. If opposing bounds
conflict, take their roots $c,f$ with $c_i>y>f_i$. Mix them with
probability $(y-f_i)/(c_i-f_i)$ on $c$. The mean records $y$ and has
cost below $G$ by cancellation of $u$. Reveal the child after this
record. Extra crossings can only help. Backward induction uses finite
lists of singletons, inherited roots and these pairwise mixtures.
Thus the inequalities characterize feasibility and both extrema are
attained, rationally for rational prices. In the other direction,
on a forcing tree the expected collection cannot exceed the weighted
root cost, by conditioning its terminal vector at each purchase.

\paragraph{Scaling and suprema.}
For $0<\epsilon<1$ simulate the word at prices
$(1-\epsilon)\lambda y$ on the processes, starting at time zero and
serializing simultaneous jumps by label and then by increasing price
within each label. Add all weights charged at a tick. These weights
are adapted, and each observation covers its reduced prices. Every
positive required threshold reached by $V/\lambda$ is then recorded
in finite time, even for an unattained supremum. Thus entry of $V/\lambda$ implies
collection at least $(1-\epsilon)\lambda g$. For $g>0$ the
probability is at most $K/((1-\epsilon)\lambda g)$.
Let $\epsilon\downarrow0$. In particular a rule with common
budget $b$ and positive guarantee $G$ gives $\kappa_K\le b/G$
for the bare game.
Conversely, uniformly permute a forcing tree of positive root sum $g$
and scale it by $K/g$. Each initial expectation is one, so one can
prepend a deterministic unit vector before the reveal.
Extend the leaves constantly. The event then holds surely at scale $K/g$. This proves
$g_K=1/\kappa_K$. More generally, for $g>0$, scaling by $\lambda$ and activating
with probability $\min(1,K/(\lambda g))$, with zeros otherwise,
gives valid inputs forcing the event on activation. In particular
$\phi_K$ is precise at every interior level (\TGD,
Proposition~F.5(d)). Take $\lambda=K\kappa_K/\alpha$ and activation
probability $\alpha$ for an optimal tree.

\begin{lemma}[Complementary slackness]\label{lem:tight}
Run an optimal rule on an optimal tree. At every positive-probability
prefix, including within a serialized jump, the nominal collection $L$,
remaining budgets $b$ and current vector $v$ satisfy
\[
                         g-L=b\cdot v .
\]
Every positive purchase is at the exact observed price. All budgets
are positive while the deficit is positive.
\end{lemma}
\begin{proof}
For terminal vector $Z$, final budgets $b^f$ and final collection $L^f$,
the nonnegative quantities
\[
 L^f-g,\qquad \sum_{\rm letters}w(v_i-y),\qquad b^f\cdot Z
\]
have expectations summing to zero, since each $wv_i$ can be replaced
in expectation by $w Z_i$. They vanish pathwise on the support.
Condition on a prefix and apply the same identity to the remaining
purchases. An exhausted label could alone advance to price one without
paying anything more, which rules out a positive deficit.
\end{proof}

\section{Sharing a stopping budget across ranks}\label{sec:groups}

We prove the upper bound in Theorem~\ref{thm:bounds}. Think of
$x=ay$ as the price in units of log account growth, for a large
rate $a$. A label that has spent a fraction $t$ of the account
can be valued at its actual level or as if it had advanced to a
higher level $z$ with credit $x_z t$. Call the latter choice
\emph{active}. A small purchase may change the maximizing choice,
raising the credit at the highest price even when the purchase
was at a much lower price.

We subtract a convex cost for the active labels together. Its
marginal cost increases with the chosen level fast enough to
control the change. For small total credit the relevant kernel
is close to $\min(s,t)(1-\max(s,t))$. The first factor controls
small spent fractions, the second those near one. A change of
exponent leaves a strict gain when account growth dilutes all the
fractions. This allows a group of relative width $(\log a)^{-10}$.

\subsection{The active profile and its marginal cost}\label{sec:profile}

Put
\[
 \begin{gathered}
 H=\log a,\quad d=H^{-10},\quad \beta=1-H^{-1},\quad L=1000H,\\
 J=a^{20},\quad Y=a^{-100},\quad \eta=a^{-40}.
 \end{gathered}
\]
Throughout the group proof $a$ is sufficiently large. All constants in $O(\cdot)$
are absolute. Consider
\[
 0<x_1<\cdots<x_n\le Y,\qquad x_n\le(1+d)x_1,\qquad n\le a^2 .
\]
The notation includes a singleton. Write $D_l=x_{l+1}-x_l$ for $l<n$, and
\[
 v_z=x_1+(x_z-x_1)/d,\qquad \alpha_z=d v_z/x_z .
\]
Thus $x_z\le v_z\le2x_1$, $\alpha_z\le2d$, and $d(v_{z+1}-v_z)=D_z$.

\paragraph{Account dynamics.}
Start with account $B=1$. At a visit to $x_j$, spend weight $Bu$, $0\le u\le1-t$,
where $t$ is this label's past total weight divided by $B$. The actual price is
$x_j/a$. Raise $t$ to $t+u$, then divide \emph{all} fractions by $1+x_j u$,
multiplying $B$ by that same factor. Consequently $B=1+a C$ for cumulative
earnings $C$, and $\sum_i x_1 t_i\le1$, since all purchases were at scaled prices
at least $x_1$. Work up to and including the first visit giving any count $N_j$
of distinct visitors to $x_j$ with $x_j N_j\ge a/(1+1/a)$. Each label visits in
sequence from level one. Hence the number of seen labels times $x_1$ is at most
$a+Y$, and $\sum_j x_j N_j\le 2an$ throughout. Omitting one label preserves the
upper bounds.

\paragraph{The penalty.}
For a set $A$ of active labels, each with endpoint $z_i$ and fraction $t_i$, put
\[
 \begin{gathered}
 T_A=\sum_{i\in A}x_{z_i}t_i,\qquad
 F(t)=t^\beta/(1-t),\quad F(1)=+\infty,\\
 W_A(r)=\sum_{i\in A}v_{z_i}(1-t_i)\ind_{\{0<r\le F(t_i)\}} .
 \end{gathered}
\]
Here $F$ denotes the profile cutoff within this section. Before the
purchase $T_A\le(1+d)x_1\sum_i t_i\le2$ and $\sum_i v_{z_i}\le3a$. Define
\begin{equation}\label{eq:act2}
 \begin{aligned}
 h_r(w)&=\min\{Lw,\,1/[1000H(r+J^{-1})]\},\\
 G(A)&=\int_0^J\int_0^{W_A(r)} h_r(w)\,dw\,dr,\\
 g_A(s)&=(1-s)\int_0^{\min(J,F(s))}h_r(W_A(r))\,dr .
 \end{aligned}
\end{equation}
We also use $G$ for the same functional of a profile $W$.

\paragraph{Tangent bound.}
The integrand defining $G$ as a function of $W$ is convex, with derivative $h_r$
of Lipschitz constant $L$. Adding one active label at $z,s$ costs $v_z g_A(s)$ to
first order. For any change $\Delta W$ the error above the tangent is between
zero and $(L/2)\int(\Delta W)^2$. In particular a single addition costs at most
$v_z g_A(s)+L v_z^2/2$, since $(1-s)^2 F(s)\le1$ for $s<1$, and at one the
profile is zero. The analogous bound for changing $v_z$ uses the square of the
difference.

\paragraph{Kernel bounds.}
Marginals are monotone in the profile and subadditive under addition of profiles,
by the same properties of $h_r$. Also $0\le g_A(s)\le (1-s)/16$ by integration of
the cap, since $\log(1+J^2)/(1000H)<1/16$. With
\[
 k_J(s,t)=(1-s)(1-t)\min\{J,F(s),F(t)\},
\quad k(s,t)=\min(s,t)(1-\max(s,t)),
\]
we have
\begin{equation}\label{eq:act3}
 \begin{gathered}
 k(s,t)-J^{-1}\le k_J(s,t)\le \min(s,t)^\beta(1-\max(s,t)),\\
 g_A(s)\le L\sum_{i\in A}v_{z_i} k_J(s,t_i).
 \end{gathered}
\end{equation}
Indeed truncation matters only if $1-\max(s,t)\le J^{-1}$, and the upper formula
is exact without truncation. For $0\le t\le1$, $t^\beta\le e^{20}(t+J^{-1})$ by
splitting at $J^{-1}$. Thus $\sum v_z t^\beta=O(T_A+a^{-19})$. If
$T_A\le H^{-4}$, the cap is inactive everywhere. In fact
$rW_A(r)\le\sum v_z t^\beta$, $W_A(r)\le 3a$, so
$L^2(r+J^{-1})W_A(r)=O(H^2)(T_A+a^{-19})<1$ for all large $a$. In this case the
upper bound on $g_A$ in \eqref{eq:act3} is equality and $G=(L/2)\int W_A^2$.

\paragraph{Concavity and dilution.}
The function $g_A$ is concave, zero at zero and one. It satisfies
\begin{equation}\label{eq:act4}
 \begin{aligned}
 g_A(\rho s)&\ge \rho^\beta g_A(s) &&(0\le\rho\le1),\\
 g_A(t)-g_A(s)&\ge -O(L)(T_A+a^{-19})(t-s) &&(t\ge s).
 \end{aligned}
\end{equation}
Indeed the primitive of $h_r(W_A(r))$, held constant beyond $J$, is nonnegative,
nondecreasing and concave, since the integrand is nonincreasing in $r$. For such
a primitive $f$, $v f(u/v)$ is concave by taking the convex combination with
weights proportional to $v$, and nondecreasing in $u$. Substitute
$u=s^\beta,v=1-s$ and extend continuously. For the first inequality use
$F(\rho s)/F(s)=\rho^\beta(1-s)/(1-\rho s)$ at interior points and concavity of
$f$ from zero. The second follows from monotonicity of $f$ and
$f(J)\le L\sum v_z t^\beta$. We will also use that $g_A(t)/t$
is nonincreasing and $g_A(t)/(1-t)$ nondecreasing where defined.

\subsection{The objective and a comparison of assignments}

At a state, each seen label is at some level $m_i$. An assignment $A$ leaves it
inactive or selects an endpoint $m_i\le z_i\le n$. Unseen labels are omitted. Let
$p$ be a probability vector on levels, with prefix masses $P_l=\sum_{h\le l}p_h$.
Put
\[
 b_m(p)=\sum_{h\le m}x_h p_h=x_mP_m-\sum_{l<m}D_lP_l,\qquad b_0=0.
\]
The objective sums $-H^{-1}\sum p_h\log p_h$ (zero terms by continuity) and the
following label scores, then subtracts $dG(A)$.
\begin{equation}\label{eq:act5}
 \begin{array}{ll}
 b_m(p) &\text{inactive},\\[2pt]
 x_z t-\sum_{l<z}D_lP_l &\text{active at }z .
 \end{array}
\end{equation}
In the second line the old level $m$ appears only through $z\ge m$. Relative to
inactivity the change before the penalty is $x_z t-\E_p c_{mz}(h)$, where
\[
 c_{mz}(h)=x_m\ind_{h\le m}+\sum_{m\le l<z}D_l\ind_{h\le l}.
\]
This is nonincreasing in $h$, equals $x_z$ on the first $m$ levels, and increases
pointwise with $z$. Use zero for inactivity and let $c_A$ be the sum. Write
$b(h)=\sum_i x_h\ind_{h\le m_i}$. Maximizing over $p$ gives
\begin{equation}\label{eq:act6}
 \begin{gathered}
 Z_A=\sum_h e^{H(b(h)-c_A(h))},\qquad
 p^A_h=e^{H(b(h)-c_A(h))}/Z_A,\\
 M_A=H^{-1}\log Z_A+T_A-dG(A).
 \end{gathered}
\end{equation}
Substitution gives an objective gap $H^{-1}\sum p_h\log(p_h/p^A_h)$, nonnegative
by $\log x\le x-1$ with equality only at $p^A$. Set $M=\max_A M_A$. The maximum
is over a finite set.

An assignment is \emph{eligible} if $M_A\ge M-\eta$ and the inequalities below
hold for every seen label with $p=p^A$ and its prefixes $P$.
\begin{equation}\label{eq:act7}
 \begin{array}{ll}
 x_z t-\E_p c_{mz}-d v_z g_A(t)\ge-\eta x_z &\text{if active},\\
 t\le P_m+\alpha_m g_A(t)+\eta &\text{if inactive},\\
 t\le P_z+g_A(t)+\eta &\text{if active at }z<n .
 \end{array}
\end{equation}
Every maximizer is eligible, even with $O(LY/d)$ in place of the tolerances. At
fixed $p$, compare respectively with deleting the active label, adding it at $m$,
and advancing its endpoint one step. The tangent errors for deletion and
insertion, divided by
$x_z$ and $x_m$ respectively, are at most $2dLY$. In the last case the linear
gain is $D_z(t-P_z-g_A(t))$ and the error at most $L D_z^2/(2d)$. Dividing by the
actual gap $D_z$ gives at most $LY/(2d)$,
uniformly in that gap. In particular an active label satisfies
$P_m\le t+\eta$ and $d g_A(t)\le t+\eta$.

\begin{lemma}[Comparison]\label{lem:comparison}
Let $A,B$ be two eligible assignments of the same state, with $B$
here denoting an assignment. Use $p,P$ for $A$, $q,Q$ for $B$. Suppose
$p_j\ge a^{-6}$ and $T_B\le H^{-6}$. Let $s$ solve
\[
                   s-\alpha_j g_A(s)=P_j.
\]
Then
\begin{equation}\label{eq:act8}
                   s\le Q_j+g_B(s)+a^{-8}.
\end{equation}
\end{lemma}
The solution is unique in $[0,1]$, since the left side is convex, starts at zero,
ends at one and is strictly increasing wherever positive. In particular
$s\ge a^{-6}$. We allow $s=1$. The comparison is asymmetric. The purchase will
use the largest root over eligible assignments, and only the assignment tested
against it needs small $T_B$.

\begin{proof}
Order the choices for each label by inactivity first and then increasing
endpoint. Let $C$ be the coordinatewise smaller of $A,B$. Denote its optimizing
law by $r$ and prefixes by $R$. The density ratios $p/r,q/r$ are nondecreasing
since the added costs are nonincreasing. Thus $P_l,Q_l\le R_l$ (the mean ratio on
a prefix is at most the overall mean). Also
\begin{equation}\label{eq:act9}
 0\le \log(Z_C/Z_A)\le H(T_A+\eta),\qquad
 0\le \log(Z_C/Z_B)\le H(T_B+\eta).
\end{equation}
Indeed $G$ is nondecreasing under endpoint increases, and \eqref{eq:act6} with
near optimality gives the bounds. For a change from $A$ or $B$ partway toward
$C$, the same calculation gives the upper bound
$H(T_{\rm old}-T_{\rm new}+\eta)$, since the original assignment is eligible and
the changed assignment has value at most $M$.

\paragraph{The change from $B$ to $C$.}
Suppose \eqref{eq:act8} fails. Then $g_B(s)<s$ and $j<n$. Put $D=R_j-P_j$. We first show
\begin{equation}\label{eq:act10}
                 R_j-Q_j\le \tfrac14 g_B(s)+O(a^{-18}).
\end{equation}
Consider labels where $B>C$, and put $w_i=x_{z_i^B}$ for these labels. Write the
individual difference in costs as a sum of prefix indicators with nonnegative
coefficients totaling at most $w_i$. For every index $l$ occurring there,
\begin{equation}\label{eq:act11}
                     1-R_l\le 2(1-t_i)+\eta.
\end{equation}
Indeed $A$ is either inactive or has a lower endpoint. Apply the second or third
line of \eqref{eq:act7} there and $g_A(t)\le(1-t)/16$. Specifically, the first
possible index is the old level $m_i$ if $A$ is inactive, and the lower endpoint
$z_i^A$ otherwise. Thus $t_i\le P_l+(1-t_i)/16+\eta$ at every such index and
$P_l\le R_l$.

First lower only the choices with $t_i\le s$ to $C$, giving prefixes $Q'$. The
complementary mass above $j$ is divided by at most
$\exp(H(\sum_{t_i\le s} w_i t_i+\eta))$ by \eqref{eq:act9}, since all
unnormalized masses increase. Moreover
$1-Q_j\le e^{H(T_B+\eta)}(1-R_j)\le 3(1-s)$
by \eqref{eq:act9} and $1-P_j=1-s+\alpha_j g_A(s)$. Hence
\[
 Q'_j-Q_j\le 3H(1-s)\Big(\sum_{t_i\le s}w_i t_i+\eta\Big).
\]
In this estimate and \eqref{eq:act12}, sums are over $B>C$. By \eqref{eq:act3},
the cap is inactive for $B$, so
\begin{equation}\label{eq:act12}
 g_B(s)\ge L\left((1-s)\sum_{t_i\le s} w_i t_i
             +s\sum_{t_i>s}w_i(1-t_i)-3a/J\right).
\end{equation}
Thus $Q'_j-Q_j\le (3H/L)g_B(s)+O(Ha/J+H\eta)$, so $Q'_j<s$ under the supposed
failure. Also $H\sum_{t_i>s}w_i\le H T_B+H\sum_{t_i>s}w_i(1-t_i)<1/10$ by
\eqref{eq:act12}, $g_B(s)<s$, $s\ge a^{-6}$. Indeed the last bound is at
most $H^{-5}+H/L+3Ha/(Js)$.

The remaining tilt taking $Q'$ to $R$ has log weights
$f(h)=H\sum_{t_i>s}(c_{i,B}-c_{i,C})(h)$ in $[0,1/10]$, using individual costs.
If $q'$ denotes the intermediate law, then
\[
 R_j-Q'_j\le Q'_j\,\E_{q'}(e^{f(1)}-e^{f(h)})
           \le 2Q'_j\,\E_r(f(1)-f(h)).
\]
For the first inequality bound the tilted prefix numerator by
$Q_j^\prime e^{f(1)}$ and the denominator from below by one after subtraction.
For the second use $e^{f(1)}-e^{f(h)}\le e^{1/10}(f(1)-f(h))$ and
$q^\prime_h/r_h\le e^{1/10}$, with $e^{1/5}<2$. By \eqref{eq:act11} this last
bound is at most $2sH\sum_{t_i>s} w_i(2(1-t_i)+\eta)$. Summing and using
\eqref{eq:act12}, $L=1000H$ and $\sum w_i\le3a$ proves \eqref{eq:act10}. The
complementary mass argument also covers $j=n$, when both masses are zero.

\paragraph{The marginal for $A$.}
We next prove, still under failure,
\begin{equation}\label{eq:act13}
            \alpha_j g_A(s)\le o(1)(D+g_B(s))+O(a^{-17}).
\end{equation}
This is where a count bound alone would be inadequate. All small factors below are uniform.

The part of $A$ also active in $B$ has marginal at most $2g_B(s)$, since the
$v_z$'s differ by a factor at most two. Use subadditivity to bound the remaining
parts separately. Among labels active only in $A$, first consider those with
$g_B(t)\ge t/(8d)$. If nonempty, take the largest such $t_0$. Necessarily
$t_0<s$, since $g_B(s)<s$ and $g_B(t)/t$ is nonincreasing for $t>0$. The profile
of this part vanishes beyond $F(t_0)$, so its marginal at $s$ is at most
$(1-s)g_A(t_0)/(1-t_0)$. By \eqref{eq:act7}, $d g_A(t_0)\le t_0+\eta$. Since
$g_B(s)/(1-s)$ is nondecreasing on $[0,1)$, the contribution after multiplication
by $\alpha_j$ is at most $16d g_B(s)+2\eta$, also at one by continuity.

For the remaining labels active only in $A$, write $z=z_i^A$, $m=m_i$, $t=t_i$.
We have $g_B(t)<t/(8d)$. Split at $m\le j$.

\emph{For $m\le j$} we claim
\begin{equation}\label{eq:act14}
                 H(1-s)\sum_{m\le j} x_m t
                   \le O(H^4)(D+Ha\eta).
\end{equation}
Take any subset $I$ of this part with $\sum_I x_m t\le H^{-4}/4$. Add it to $B$,
activating at the initial endpoints $m$, and denote the added assignment alone by
$I_m$. Both the old and enlarged costs are quadratic by
Section~\ref{sec:profile},
since $H^{-6}+H^{-4}/4\le H^{-4}$ eventually. The increase in $dG$ equals
\[
 d\sum_I v_m g_B(t)+\tfrac d2\sum_I v_m g_{I_m}(t)
   \le \tfrac14\sum_I x_m t+\tfrac{1+d}{2}\sum_I x_m(t+\eta).
\]
The first term uses $v_m\le2x_m$ and $g_B(t)<t/(8d)$.
For the second term, $W_{I_m}\le W_A$, $v_m\le v_z$ and \eqref{eq:act7} give
$d v_m g_{I_m}(t)\le x_z(t+\eta)$. The coefficient left on the credit is at least
$1/4-d/2\ge1/5$. Hence near optimality of $B$ gives
\begin{equation}\label{eq:act15}
 \tfrac H5\sum_I x_m t
 \le -\log\E_q\exp\left(-H\sum_I x_m\ind_{h\le m}\right)+O(Ha\eta).
\end{equation}
The right side can only increase on replacing $q$ by $r$. Indeed $Q_l\le R_l$,
and the exponential is nondecreasing in $h$, so its expectation under $q$ is at
least its expectation under $r$ by summing its nonnegative increments. Starting
from $r$, this tilt is supported in the first $j$ positions in the sense that it
is one afterwards. Its new prefix is at least $P_j$, because all remaining costs
to reach $A$ are nonincreasing. For $R_j<1$, the negative log expectation is
therefore at most $\log((1-P_j)/(1-R_j))$, by comparing complementary masses. If
$D\ge(1-s)/2$, \eqref{eq:act14} follows directly from the total credit bound (and
is trivial at $s=1$). Otherwise $1-R_j\ge (1-s)/2>0$, and the logarithm is at
most $2D/(1-s)$. Partition this part greedily into $O(H^4)$ subsets as above,
since each entry is at most $Y$, the sum is at most two and
each completed subset except the last has mass at least $H^{-4}/8$. Summing
\eqref{eq:act15} proves \eqref{eq:act14}.

\emph{For $m>j$} write $W=\sum_{m>j} x_m$ over this remaining part. On the prefix
through $j$, the additional costs going from $C$ to $A$ are at least $W$. Thus
$P_j\le e^{-HW} Z_C/Z_A$, so \eqref{eq:act9} and $P_j\ge a^{-6}$ imply
$HW\le 9H$. Moreover
\begin{equation}\label{eq:act16}
       P_j H\sum_{m>j} x_m(1-t)
          \le (1+HW)D+P_j HW\eta.
\end{equation}
Indeed tilt $p$ by $f(h)=H\sum_{m>j}x_m \ind_{h\le m}$ alone (log weights). The
resulting prefix is at most $R_j$. Its increase is at least
$P_j\E_p[1-e^{-(HW-f(h))}]$, by bounding the normalizer by $e^{HW}$. Use
$1-e^{-u}\ge u/(1+HW)$ on this interval and $P_m\le t+\eta$ from \eqref{eq:act7}.

\paragraph{Combining the estimates.}
Any subcollection $I$ contributes at most
\[
 \alpha_j g_{A|I}(s)\le O(dL)\left(\sum_{i\in I}x_{m_i} k(s,t_i)+a/J\right)
\]
by \eqref{eq:act3}, since $v_z\le2x_m$ and
$\min(s,t)^\beta\le e^{20}(\min(s,t)+J^{-1})$. Thus the contribution to
$\alpha_j g_A(s)$ of the part in \eqref{eq:act14} is at most
$O(dH^4)(D+Ha\eta)+O(dLa/J)$, since $k(s,t)\le t(1-s)$. For \eqref{eq:act16} it
is at most $O(dL)s\sum_{m>j}x_m(1-t)+O(dLa/J)$, using $k(s,t)\le s(1-t)$. First
use $W\le9$ here. By \eqref{eq:act10} and failure,
$D\le s+g_B(s)/4+O(a^{-18})\le 2s$. The bounds just obtained and $g_B(s)<s$ give
$s-P_j=o(s)$, since $dH^4,dL\to0$ and $s\ge a^{-6}$. Now $s\le2P_j$, so use
\eqref{eq:act16} to replace the last part by $O(dH)(D+H\eta)+O(dLa/J)$. Together
these prove \eqref{eq:act13}.

Finally, $s-Q_j=(s-P_j)-D+(R_j-Q_j)$. Equations \eqref{eq:act10} and
\eqref{eq:act13} give $s-Q_j\le g_B(s)/2+O(a^{-17})$, contradicting failure.
\end{proof}

\subsection{The rule and the one-step inequality}

At a visit to $x_j$ erase just the visiting label from the pre-move state for
purposes of the calculation. For each eligible assignment $A$ of the remaining
state with $p_j^A\ge a^{-6}$, form the root $s$ of $s-\alpha_j g_A(s)=P_j^A$ as
in Lemma~\ref{lem:comparison}. Let $S$ be the largest of these numbers, or zero
if the list is empty. On the visiting label with fraction $t$ use
\[
                         u=(S-t)_+,\qquad s^+=t+u .
\]
All choices are finite, with unique scalar roots. No tie-breaking assumption
about the maximizing assignments is used.

\begin{lemma}[One step]\label{lem:step}
For the full state objective \eqref{eq:act5}--\eqref{eq:act6}, uniformly over moves,
\begin{equation}\label{eq:act17}
                      M_{\rm new}-M_{\rm old}\le x_j u+O(x_j a^{-6}).
\end{equation}
\end{lemma}
\begin{proof}
Fix any maximizing assignment of the full new state and denote its restriction to
the other labels by $B'$. In the rest of this section let $q,Q$ be the law and
prefixes obtained by \eqref{eq:act6} \emph{on the erased state} for $B'$. Write
$\rho=1/(1+x_j u)$. The other labels' new fractions are the old ones times
$\rho$.

\paragraph{Erasure.}
First, $B'$ is eligible on the erased pre-move state. Indeed the total score of a
single label at fixed distribution is $O(Y)$ in absolute value, including its
incremental penalty by Section~\ref{sec:profile}. To bound changes on the other
labels put
\[
 w_t(r)=(1-t)\ind_{0<r\le F(t)},\qquad 0<r<J .
\]
For $|s-t|\le Y$,
\[
              \int_0^J |w_s-w_t|\,dr\le O(J^2 Y^\beta).
\]
The truncated endpoint is $\min(J,F(t))$. Where $F(t)\le J$, $1-t\ge 1/(3J)$ for
large $J$ (separate $t\le1/2$ and $t>1/2$). Use
$|s^\beta-t^\beta|\le |s-t|^\beta$ by subadditivity, and if the interval
straddles the cutoff compare at the cutoff. The height change adds at most $JY$.
Hence for the other labels the profile changes in $L^1$ by $O(aJ^2Y^\beta)$. The
resulting change of $G$ is $O(La^2 J^2Y^\beta)$ since $W\le 3a$. The total change
in the objective, uniformly over assignments and extensions, is $o(\eta)$,
including the change of linear credits $O(aY)$. This gives near optimality by
restriction and extension (extend an erased maximizer by inactivity).

The full new optimizing law differs from $q$ on any event by $O(HY)$, since the
additional score before entropy changes each log weight by $O(HY)$. Uniformly in
$s$ the change of $g$ from the profile change, including the added label, is
$O(L(aJ^2Y^\beta+Y))$, using $\int w_t\le1$. Changing its argument by $Y$ costs
$O(LaJ^2 Y^\beta)$ by the same estimate on $w_t$. All these quantities, as well
as $LY/d$, are $o(\eta)$ since $Y^\beta=e^{100}Y$. The three normalized local
inequalities \eqref{eq:act7} therefore transfer from the full maximizer to $B'$.
For the first one use $0\le c_{mz}\le x_z$ and the pointwise relative bound
$e^{O(HY)}$ on the two laws.

\paragraph{Dilution surplus.}
The erased objective at the new fractions with this assignment falls from its old value by at least
\begin{equation}\label{eq:act18}
                      x_j u\,T_{B'}/(3H)-O(x_j u a\eta) .
\end{equation}
Indeed the erased log partition is unchanged and the linear loss is
$(1-\rho)T_{B'}$. By convexity the saving on the penalty is at most
\[
 d\sum_{B'}v_z(g_{B'}(t_i)-g_{B'}(\rho t_i))
 \le (1-\rho^\beta)(T_{B'}+3a\eta)
\]
by \eqref{eq:act4} and \eqref{eq:act7}. On $[1/(1+Y),1]$ the derivative of
$v^\beta$ is at most $1-1/(2H)$ for large $a$. Also $1-\rho=x_j u/(1+x_j u)$.
This proves \eqref{eq:act18}.

\paragraph{Restoring the visitor.}
Write $g=g_{B'}$. With the visiting label the candidate scores at fraction $v$,
using the erased pre-move law and marginal, are
\begin{equation}\label{eq:act19}
 b_m(q)\quad\text{or}\quad
 A_z(v)=x_z v-\sum_{l<z}D_l Q_l-d\,v_z g(v),\qquad z\ge m.
\end{equation}
At the old state these give lower bounds, up to $O(LY^2)$, on the amount that can
be added to the erased objective for $B'$, by testing the same $q$ and using the
tangent error. At $j>1$ the old level is $j-1$, so any $z\ge j$ is a legal old
endpoint. At $j=1$ the old contribution is zero and $A_z(0)\le0$ is still a lower
bound. At the new state the chosen score in \eqref{eq:act19} at $m=j,v=s^+$ is an
upper bound up to $o(x_j\eta)$ on the increment over the new erased objective for
$B'$. Indeed the erased part at the full optimizing law is bounded by its own
maximum. For the added label use the lower tangent for the penalty, then replace
the full law, the new marginal and $\rho s^+$ by $q,g,s^+$, respectively. The
errors just bounded are multiplied by $O(x_j)$, since all the group prices are
comparable. Also $LY^2$ in the old bound can throughout be taken as
$O(L x_j^2)=o(x_j\eta)$.

We compare these scores, leaving \eqref{eq:act18} available to pay an excess.

\emph{Inactive.} If the new label is inactive and $q_j<a^{-6}$, the increase over
old inactivity is $x_j q_j$. Otherwise, for inactive status with $q_j\ge a^{-6}$,
compare with $A_j(t)$. The difference is $x_j(Q_j-t+\alpha_j g(t))$. The root for
$B'$ occurs in the list. If $t$ is at or beyond this root, the difference is
nonpositive. If below, use \eqref{eq:act4} between $t$ and the root, whose
distance from $t$ is at most $u$. The difference is at most
\begin{equation}\label{eq:act20}
                      x_j u\{1+O(dL)(T_{B'}+a^{-19})\}.
\end{equation}

\emph{Active with zero purchase or large credit.} For a new active endpoint
$z\ge j$ compare with the same endpoint before the move. By \eqref{eq:act4} its
increase is bounded by \eqref{eq:act20} plus $(x_z-x_j)u$. This is sufficient if
$u=0$ or $T_{B'}>H^{-6}$, since $x_z-x_j\le d x_j$ and $d=o(H^{-7})$.

\emph{Active with small credit.} Suppose now that $T_{B'}\le H^{-6}$ and $u>0$.
Then $s^+=S$ comes from an eligible assignment, so \eqref{eq:act8} applies with
$B'$ as the second assignment. Exactly
\[
       A_z(S)-A_j(S)=\sum_{l=j}^{z-1}D_l(S-Q_l-g(S))\le d x_j a^{-8}.
\]
Use the old endpoint $j$ and \eqref{eq:act20} for $A_j(S)-A_j(t)$.

Since $dL=o(1/H)$, \eqref{eq:act18} absorbs the terms proportional to $T_{B'}$,
including the price difference in the large-credit case. In this subtraction, the
same erased assignment $B'$ is used to lower bound the old maximum and to
evaluate the chosen new maximizer. This proves \eqref{eq:act17}.
\end{proof}

\paragraph{Growth at the required count.}
Initially $M=(\log n)/H\le2$. On reaching the required count, test the point mass
at that price with all labels inactive to see $M\ge a/(1+1/a)$. Summing
\eqref{eq:act17} costs $O(a^{-6}\cdot 2an)=o(1)$ in errors. Thus
$\sum_{\rm visits}x_j u\ge a-3-o(1)$. Since $\log(1+x_j u)\ge(1-Y)x_j u$, the
resulting account satisfies
\begin{equation}\label{eq:act21}
                              \log B\ge a-5.
\end{equation}

\subsection{Covering all ranks}\label{sec:assembly}

\begin{proof}[Proof of Theorem~\ref{thm:bounds}, upper bound]
Write $X=\log K$ and $\psi=\log X$.

Set $a=\psi+\log\psi+10\log\log\psi$, $R_0=\lceil a^{101}\rceil$ for large $K$.
For $r\ge R_0$ start the rank mesh at $K$ and replace the last rank $m>R_0$ by
$\max(R_0,\lceil m/(1+1/a)\rceil)$ until done. It decreases strictly. Every rank
$r$ in this range has a mesh point $r'$ with $r\le r'\le (1+1/a)r$. Thus an
$r$-trigger supplies the required count for $x=a/r'$. These prices satisfy
$x\le Y$. Group them from lowest to highest, taking each maximal consecutive
group of ratio at most $1+d$. Except possibly at the last step, successive log
prices differ by at least $1/(3a)$ for large $a$, since the rounded ratio of
consecutive ranks in the decreasing direction is at most $1/(1+1/a)+1/R_0$. This
gives $n\le a^2$. The starts of consecutive groups have ratio greater than $1+d$,
giving $O(1+X/d)$ accounts.

For each $r<R_0$ use an individual account initially one at price $1/r$. If
$r>a$, multiply it on each visit by $(1-a/r)^{-1}$ and spend its new value in
weight. It equals $1+aC$ and reaches at least $e^a$ in $r$ visits. If $r\le a$,
on the first visit spend $(e^a-1)r/a$ to make the account $e^a$, then stop. Each
label's total weight in any one account is at most that account, including in the
groups.

Scale all initial accounts and all weights by $e^{5-a}$ and stop when their sum
first reaches one, buying only the required fraction on the last move. Here the
sum refers to the \emph{account values}. The per-label bound by the sum persists
on a partial move by linear interpolation. With $N$ accounts, the starting sum is
\[
          N e^{5-a}=O\big((a^{101}+X(\log a)^{10})e^{-a}\big)=O(1/a),
\]
since $e^a=X\psi(\log\psi)^{10}$, $a/\psi\to1$ and $\log a/\log\psi\to1$. By
\eqref{eq:act21} or the individual account calculation, a trigger forces
stopping, possibly earlier than the trigger. The earnings are then
$(1-Ne^{5-a})/a$. Use Section~\ref{sec:game}, ignoring unused grid levels, to
obtain $\kappa_K\le a+O(1)$. This is a finite rule even though evaluating its
objective can be expensive. No measurable selection over an infinite path space
is required.
\end{proof}

\section{Martingale lotteries with overlapping continuations}\label{sec:lower}

We work at unit Simes scale. A tree of root sum $1/z$ forcing
$T\ge1$ certifies factor $z$. Zero extension preserves such a
certificate. We first quantify the loss in using disjoint equal
blocks at every stage. This will also supply finite starting trees
for the induction.

\subsection{The best equal-block composition}

The operation of \TGD, Lemma 5.10, on a factor $z\le b$ in dimension
$m$ gives a factor
\[
                       f_b(z)=\frac{z}{1-(1-z/b)^b}
\]
in dimension $bm$, for an integer $b\ge2$. Indeed, try $b$ blocks
successively with conditional win probability $z/b$, stopping at the
first win. On a win use the tree in that block with its labels
uniformly permuted, and use zero elsewhere. The all-failure terminal
vector is zero. Before its trial, each member of a reached block has
conditional terminal mean $(z/b)/(zm)=1/(bm)$. Total failure hence
forces the last rank, and the root cost is the probability of a win
divided by $z$. Starting at $z=1$, any fixed target is reached
in finitely many steps by keeping $b$ larger than that target.
Until the target is reached the denominator of $f_b$ is bounded
away from one.

\begin{proposition}\label{prop:blocks}
Let $L_K$ be the largest factor from $1$ by these compositions with
product of block counts at most $K$, allowing weakening of an input
factor. Then
\[
                 L_K=\psi+\log\psi-\log\log\psi-\log2+o(1).
\]
\end{proposition}

\begin{proof}
The lower estimate is the composition construction of \TGD,
Appendix E.1. For completeness one can take, at stage $i$,
$b_i=\max\{\lceil(\log(i+e^e))^2\log\log(i+e^e)\rceil,
\lceil z_{i-1}\rceil\}$. With $z_0=1$ and $z_i=f_{b_i}(z_{i-1})$, a step increases
$z$ by at most $z/(e^z-1)\le1$. Moreover $e^{z_i}-e^{z_{i-1}}\le
C z_{i-1}$ for an absolute $C$, using $e^u-1\le(e-1)u$ for
$0\le u\le1$. Thus $e^{z_i}\le e+C i z_i$ and $z_i=O(\log(i+1))$.
Hence the first term in the maximum defining $b_i$ eventually dominates.
Now $z_{i-1}^2/b_i=o(1)$, so
$(1-z_{i-1}/b_i)^{b_i}=(1-o(1))e^{-z_{i-1}}$.
The increment of $e^z$ is at least $(1-o(1))z$. Summing first with
$z\ge1$ gives $z_i\ge\log i-o(1)$, and summing again gives
$e^{z_d}\ge(1-o(1))d\log d$. For $K_d=\prod_{i\le d}b_i$,
$\log K_d\sim 2d\log\log d$ by summing the log counts. For
$K_d\le K<K_{d+1}$, therefore,
$\psi=\log d+\log\log\log d+\log2+o(1)$. This yields the lower bound.

For the reverse inequality we can keep increasing steps only.
The map $f_b$ is increasing on $(0,b]$ since its denominator is
concave and vanishes at zero, and $f_b(b)=b$. A factor above $b$
therefore cannot benefit from that step. For $b\ge z\to\infty$,
$\xi=(1-z/b)^b\le\exp(-z-z^2/(2b))$, including $b=z$. Since
$f_b(z)-z=z\xi/(1-\xi)=o(1)$ uniformly,
\[
                    e^{f_b(z)}-e^z\le(1+o(1))z e^{-z^2/(2b)} .
\]
For $b<z^2/\log z$ the increment divided by $\log b$ is
$O(\sqrt z)$. Otherwise $\log b\ge2\log z-\log\log z$.
Thus the increment per unit of $\log b$ is at most
$(1+o(1))z/(2\log z)$. Sum after a fixed large cutoff, using
monotonicity of $z/\log z$ there. The telescoped increment before
that cutoff is bounded because each step raises $z$ by at most one.
Letting the cutoff grow gives, for the optimal $Z=L_K\to\infty$,
\[
                    e^Z\le(1+o(1))\,Z\log K/(2\log Z).
\]
Taking logarithms first gives $Z\sim\psi$ with the lower bound, then
the stated upper estimate.
\end{proof}

\subsection{The construction and the induction}

A trial need only bring the labels in its own group to $1/K$. The
subsequent experiment can occupy a larger interval, provided its
initial capital is concentrated on that group. We maintain this
concentration by ordering labels before any final symmetrization.

\begin{proof}[Proof of Theorem~\ref{thm:bounds}, lower bound]
Fix
\[
 C=12,\quad X_0=e^{32},\quad c_0=1/8192,\quad
 C_1=40,\quad C_2=2,\quad C_3=1100.
\]
With a fixed shift $L_0\ge0$ chosen below, write
\[
 X=\log K-L_0,\qquad z=z(X)=\log X+\log\log X-C .
\]
For $X\ge X_0/2$ we construct a finite tree forcing $\sims$, with
ordered root vector $v$ satisfying
\begin{equation}\label{eq:tail}
 \sum_{j=1}^K v_j=1/z,\qquad
 z\sum_{j>m}v_j\le 8\exp(-zm/(8K))\quad(0\le m\le K).
\end{equation}
Here the order means the assigned positions $1,\ldots,K$, without
sorting by value.

\paragraph{Initialization.}
By Proposition~\ref{prop:blocks}, some fixed finite tree on $M$ labels
has root sum at most $1/z(X_0)$. Choose $L_0$ so large that
\[
       M\max\{1,z(X_0)/(8\log8)\}\le \exp(L_0+X_0/2).
\]
For $X_0/2\le X\le X_0$ use that tree on the first $M$ labels, with
the other labels zero. Add a constant to the first coordinate at
every node to obtain the required root sum. The right side of
\eqref{eq:tail} is at least one through $m=M$ and the tail thereafter
vanishes. This starts strong induction on $K$.

\paragraph{Partition and dimensions.}
Suppose $X\ge X_0$. For $L=\log X\ge32$ we have
$L/2\le z\le2L$ and $K\ge e^X$. In particular
\[
                32z(1+z)^2<K,\qquad 8192(1+z)^4<K
\]
by $1+z\le X$ and $e^X\ge X^6/720$. Partition the labels in order.
For group $i$ let $a_i$ be the number of preceding labels, $m_i$ its
size, $s_i=za_i/K$, $d_i=zm_i/K$ and $u_i=1+s_i$. Put
$h_i=1/(16u_i^2)$. While $z-s_i>2h_i$, take
$m_i=\lfloor h_i K/z\rfloor$. Otherwise take the remainder. Then
\[
               \frac{1}{32u_i^2}\le d_i\le\frac{1}{8u_i^2}.
 \tag{B}\label{eq:blocks}
\]
Indeed the rounding unit $z/K$ is below $h_i/2$. Every ordinary step
leaves more than its own $h_i$, hence more than the next, and the
first step cannot be final.

On a win at $i$ use a continuation starting at label $a_i+1$ of length
\[
 n_i=\max\left\{m_i,\min\left\{K-a_i,
                  \left\lfloor\frac{d_iK}{128u_i^2}\right\rfloor
                         \right\}\right\}.
 \tag{N}\label{eq:length}
\]
We claim
\[
 c_0 u_i^{-4}\le n_i/K\le 1/16 .
\]
The quantity being rounded down is at least $K/(4096u_i^4)\ge2$.
The available suffix is at least $K/2$ if $s_i\le z/2$ and otherwise
contains $m_i\ge K/(32zu_i^2)\ge K/(64u_i^3)$ labels. For the upper
bound use $m_i/K\le1/(8z)$ and $d_i/(128u_i^2)\le1/(1024u_i^4)$.
With $\ell_i=\log(K/n_i)$, $X_i=X-\ell_i$ and $z_i=z(X_i)$ it follows
that
\[
 X_i\ge X/2,\qquad z/2\le z_i\le z,\qquad
 z-z_i\le C_1(1+\log u_i)/X .
 \tag{D}\label{eq:loss}
\]
Indeed $\ell_i\le\log8192+4\log u_i<X/2$, and $z'\le4/X$ on
$[X/2,X]$. The resulting bound on $z-z_i$ is below $z/2$.
In particular each child is smaller and is in the induction domain.

\paragraph{The trials.}
Take the inductive tree on $n_i$ labels. Let $\beta_i$ be the fraction
of its initial sum in the first $m_i$ positions. If $n_i=m_i$ then
$\beta_i=1$. Otherwise $128u_i^2 n_i\le z m_i$, so
$z_i m_i/n_i\ge64u_i^2$. From \eqref{eq:tail},
\[
                 1-\beta_i\le\epsilon_i:=8e^{-8u_i^2}.
\]
Permute these first $m_i$ positions uniformly, revealing the
permutation only after a win. Keep the later positions in order.
Try the groups in order until the first success, with probabilities
\[
 \rho_i=\frac{z_i m_i}{K\beta_i}=\frac{z_i d_i}{z\beta_i},\quad
 R_i=\prod_{h<i}(1-\rho_h),\quad w_i=R_i\rho_i,\quad
 \zeta=\prod_i(1-\rho_i).
\]
Here $\rho_i$ is conditional on reaching group $i$, $w_i$ is its
unconditional winning probability, and $\zeta$ is the probability
of total failure. Since $\epsilon_i\le1/(256u_i^2)$,
$d_i/2\le\rho_i\le d_i/(1-\epsilon_i)\le2d_i\le1/4$ and
$R_i\le e^{-s_i/2}$.

On a win run the continuation, with zeros outside its interval. On
total failure use terminal vector zero. At all times use conditional
means of the terminal vector, revealing the trials, permutation and
continuation in that order. Before trial $i$, given the preceding
failures, each member of group $i$ has value
\[
                 \rho_i\,\frac{\beta_i}{z_i m_i}=\frac1K .
\]
Indeed later winning intervals contain none of this group's labels.
Thus on total failure all $K$ labels have recorded $1/K$. On a win
the revealed continuation forces entry. Overlap between continuations
is harmless since their winning events are disjoint.

\paragraph{Cost.}
For $s_i\le s\le s_i+d_i$ we have $1+s\le(9/8)u_i$, so integration
of $(1+s)^{-2}$ gives $\sum_i d_i/u_i^2\le(9/8)^2$. Using
$-\log(1-r)\le r+2r^2$ for $0\le r\le1/2$,
\[
 -\log\zeta-z
 \le\sum_i(2d_i\epsilon_i+8d_i^2)
 \le(2/256+1)(9/8)^2<C_2 .
\]
Also $w_i\le2d_i e^{-s_i/2}$ and \eqref{eq:loss} gives
$z/z_i-1\le80(1+\log u_i)/(Xz)$. Hence
\[
 \sum_i w_i(z/z_i-1)
 \le \frac{160 e^{1/16}}{Xz}\int_0^\infty e^{-s/2}(1+s)\,ds
 =\frac{960e^{1/16}}{Xz}<\frac{C_3}{Xz}.
\]
We used $s-s_i\le1/8$ on each group interval. Since
$\zeta\ge e^{C-C_2}/(X\log X)>C_3/(Xz)$, the root sum multiplied
by $z$ is at most $1-\zeta+C_3/(Xz)\le1$. Pad the first label by
the constant deficit in root sum at every node. This preserves the
martingale property and all previous hits.

\paragraph{Propagation of concentration.}
Put $t=zm/K$. When $t\le8\log8$ the total sum suffices. Otherwise
consider first the groups with $s_i<t/2$. For these,
$t-s_i>d_i$, so $m-a_i\ge m_i$. The entire permuted prefix lies
inside the first $m$ positions. If the continuation extends past $m$,
its cutoff has scaled length
\[
          z_i(m-a_i)/n_i\ge (z/2)(m/2)/(K/16)=4t .
\]
Thus its tail fraction is at most $8e^{-t/2}$ by induction.
All later groups together win with probability at most $e^{-t/4}$ by
the survival bound. Since $z/z_i\le2$ and the pad is outside the tail,
\[
 z\sum_{j>m}v_j\le16e^{-t/2}+2e^{-t/4}\le8e^{-t/8}.
\]
For the last inequality divide by the right side and use
$e^{-t/8}<1/8$. This proves \eqref{eq:tail} and closes the induction.
Only now permute all labels and scale as in Section~\ref{sec:game}.
With the fixed shift $L_0$ this gives
$\kappa_K\ge z=\psi+\log\psi-12+o(1)$.
\end{proof}

\subsection{Why longer suffixes alone do not improve the coefficient}

Theorem~\ref{thm:bounds} already excludes a second-order coefficient
above one for every martingale tree, even with adaptive choices and
simultaneous updates of all remaining labels. The next Lyapunov
argument explains the obstruction inside the recursion itself. Even if
a child can use almost the entire available suffix, its capital
distribution must change as the construction is iterated.

\begin{proposition}[Bounded moment obstruction]\label{prop:moment}
Keep the rounded partition of \eqref{eq:blocks}, the ordered placement
of the child, the uniform permutation of its first $m_i$ positions
and the exact pre-padding trial values $1/K$. Allow any continuation
length $m_i\le n_i\le K-a_i$ with $n_i<K$, and any nonnegative
constant padding to the prescribed root sum. No such recursive
family can have root sums $1/z$ at all sufficiently large dimensions
for
\[
 z=z(X)=\log X+c\log\log X-C,\qquad X=\log K-L_0,
\]
with fixed $c>1$ and fixed shifts $C,L_0$.
\end{proposition}

\begin{proof}
Put $d=1/16$. The rounding proof still applies for large $K$. All
$d_i\le d$ eventually, since the last group starts at $z-O(1)$.
Also $d_1\to d$, $d_2\to d/(1+d)^2$ and
$m_i/K\ge 1/[32z(1+z)^2]$. Hence $\ell_i=\log(K/n_i)=O(\log z)$
uniformly and, with $z_i=z(X-\ell_i)$,
$\ell_i/X\le z-z_i=O(\ell_i/X)$ by differentiation.

Normalize each child's root to a probability distribution by multiplying
it by $z_i$, and keep the notation $\beta_i$ for its prefix mass.
The pre-trial means and the requirement that the root cost before
padding be at most $1/z$ imply
\begin{equation}\label{eq:fair}
 \rho_i=\frac{d_i z_i}{z\beta_i},\qquad
 w_i=\rho_i\prod_{h<i}(1-\rho_h),\qquad
 \sum_i w_i(z/z_i-1)\le\zeta=\prod_i(1-\rho_i).
\end{equation}
A reached group needs $\beta_i>0$. Since $z_i<z$, a certain win
at any reached group would contradict the last inequality. In
particular $\zeta>0$. Using $\beta_i\le1$ and $\sum_i d_i=z$ gives
\begin{equation}\label{eq:survival}
 \begin{aligned}
 \zeta&\le(1-\rho_1)\exp\left(-\sum_{i\ge2}d_i z_i/z\right)
            \le O(1)(1-\rho_1)e^{-z},\\
 \sum_i w_i\ell_i&\le Xz\zeta
             =O(z^{1-c})(1-\rho_1).
 \end{aligned}
\end{equation}
Here the sum in the exponent before negation is at least
$z-d_1-O(\log z/X)$, and $e^{-z}=e^C/(X(\log X)^c)$.

Consider the bounded moment of the ordered root $v$,
\[
 D_K=\sum_j z v_j f(zj/K),\qquad
 f(t)=\min\{d,(t-d)_+\}.
\]
We claim, for some fixed $b>0$,
\begin{equation}\label{eq:moment}
 D_K\ge\sum_i w_i D_{n_i}+b(1-\rho_1)-2d\sum_i w_i\ell_i .
\end{equation}
The slope of $f$ in log position lies between zero and $2d$ almost
everywhere. A child position $j$ outside its permuted prefix moves
from $t=z_i j/n_i$ to $z(a_i+j)/K\ge e^{-\ell_i}t$, losing at most
$2d\ell_i$ in $f$. Within the prefix the old $t$ is at most
$d_i e^{\ell_i}$, so even losing the entire old contribution costs
at most $2d\ell_i$ per unit mass, as $f(d_i)=0$.

In group two the new mean of $f$ over the permuted prefix converges
to $d/[2(1+d)^2]$, the average over the interval from $d$ to
$d+d/(1+d)^2$. Its mass with weights $w_i$ is
$w_2\beta_2=(1-\rho_1)d_2 z_2/z$. Thus $b=d^2/[20(1+d)^2]$
suffices for large $K$. The actual normalized weights $w_i z/z_i$
are at least $w_i$ on the nonnegative new moments, and padding only
adds to them. This proves \eqref{eq:moment}.

Put $p_i=w_i+\zeta\ind_{\{i=1\}}$ to obtain probabilities. The extra
cost of the missing weight and of adding the logarithms below is
bounded by
\[
 (1+2d)\sum_i w_i\ell_i+\zeta(d+\ell_1)=o(1-\rho_1)
\]
by \eqref{eq:survival}, uniformly even when $\rho_1$ approaches one.
It follows from \eqref{eq:moment} that
\[
               D_K\ge\sum_i p_i\big(D_{n_i}+\log(K/n_i)\big).
\]
Iterate until the first dimension below a fixed sufficiently large
cutoff $K_0$. Every branch terminates by strict descent. The exit
moments are nonnegative and the logarithms telescope, giving
$D_K\ge\log(K/K_0)$, contrary to $D_K\le d$.
\end{proof}

This moment argument uses the placement of every position after
the permuted prefix. The stopping budget of Section~\ref{sec:groups}
applies independently of this restriction.

\section{Potential bounds and restrictions on spending}\label{sec:potential}

For comparison we give a short proof of the potential asymptotic of
He \cite{he} (version~2). This gives the optimization underlying
Table~\ref{tab:practical}. Let $N_v(y)=\#\{i:v_i\ge y\}$. In the
notation of \TGD, Definitions 4.7 and D.1, a rate-$a$ potential is
\[
 \Phi(v)=\int_{(0,\infty)}\varphi_y(N_v(y))\,\nu(dy),\qquad
 0\le\varphi_y(i)-\varphi_y(i-1)\le ay\,\varphi_y(i)
\]
for $a>0$, $1\le i\le K$, and a Borel measure $\nu$ on $(0,\infty)$. The terms
are nonnegative, measurable
in $y$, with integrable initial value and with $\varphi_y(K)$
integrable over every $(0,x]$. Finite sums are included. For
$\Phi(0)<1$ and $\Phi\ge1$ on $\sims$, the bound is
$a/(1-\Phi(0))$ by \TGD, Corollary 4.10 and Theorem D.2.
Write $C_K(a)$ for the infimum at fixed rate and
$\kappa_K^{\pot}=\inf_{a>0} C_K(a)$.

\subsection{Reduction to a triangular system}
At $y\ge1/a$ a jump to one on first arrival is free of initial mass.
For $1\le a<K$ put this automatic term at $1/\lfloor a\rfloor$.
It covers every rank $r\le a$ and satisfies the rate inequality.
For $a<1$ omit it. For $a\ge K$ use $1/K$ alone, giving $C_K(a)=a$. Test each remaining
minimal vector with $r$ entries $1/r$ and the rest zero. Every
contributing level sees $r$ arrivals and its multiplier is at most
$(1-ay)^{-r}$. Move that level up to $1/j$, where
$j=\min(K,\lfloor1/y\rfloor)$, preserving all contributing ranks
$r>a$ and increasing the allowed multiplier. Discard levels with no
such ranks. Divide initial masses by $1-\Phi(0)$ before grouping them
as $w_j$. For the integral form this groups the finite measure
$\varphi_y(0)\nu(dy)$ on the same intervals. Then $1+\sum w_j\le1/(1-\Phi(0))$.
Conversely use masses
$w_j/(1+\sum w_j)$ and saturate the geometric growth bound. The
minimal vectors suffice by monotonicity, so for $0<a<K$,
\[
 \begin{split}
 C_K(a)&=a\left(1+\min_{w\ge0}\sum_{j>a}w_j\right),\\
 \sum_{j=r}^K W_{rj} w_j&\ge1\quad (a<r\le K),\qquad
 W_{rj}=(1-a/j)^{-r}-1 .
 \end{split} \tag{P}\label{eq:pot}
\]
The equality system has positive solution by descending in $r$,
since each previous contribution strictly decreases. The transposed
equality system has positive solution by ascending in $j$ for the
same reason. The two objectives agree by multiplication, proving
optimality in \eqref{eq:pot}.

\subsection{The optimal potential asymptotic}
Set $X=\log K$ and $\Lambda(a)=\int_0^a(e^s-1)\,ds/s$. The construction
of \TGD, Proposition 5.3, uses $w_K=1/\Lambda(a)$ and
$w_j=\log(1+1/j)/\Lambda(a)$ for $a<j<K$. Indeed the terms $j<K$
dominate the integral of $(e^{ary}-1)/y$ from $1/K$ to $1/r$,
divided by $\Lambda(a)$. The last term covers the remainder since
$e^u-1\ge\Lambda(u)$. Thus at $a=\psi+2\log\psi$,
\[
 C_K(a)\le a+a(1+X)/\Lambda(a)=a+1+o(1)
\]
by $\Lambda(a)\sim e^a/a$ as $a\to\infty$.

It suffices now to consider $0<a\le2\psi$. Put $R_0=\lceil X^4\rceil$.
Sum the constraints in \eqref{eq:pot} for $r\ge R_0$ with weights
$1/r$. For $j\ge R_0$ set $b_j=-j\log(1-a/j)=a+O(a^2/R_0)$.
By extending down to rank one and bounding the excess of an increasing
right Riemann sum by its last rectangle,
\[
 \sum_{r=R_0}^j\frac{W_{rj}}{r}
 \le\Lambda(b_j)+\frac{e^{b_j}-1}{j}
 \le(1+o(1))\Lambda(a).
\]
The last estimate is uniform even at small rates, by
$\Lambda(a)\ge a$, $\Lambda'(s)\le e^s$ and $e^{b_j}-1\le b_j e^{b_j}$.
The harmonic sum is $X-O(\log X)$, giving
\[
                    C_K(a)\ge a+(1-o(1))aX/\Lambda(a).
\]
Bounded rates cost at least order $X$. For diverging rates the
second term excludes $a\le(1-\eta)\psi$ for any fixed $\eta>0$,
while the first excludes $a\ge(1+\eta)\psi$ near the optimum.
Thus $a/\psi\to1$ along near minimizers. Writing
$s=a-\psi-2\log\psi$ gives a lower bound
$\psi+2\log\psi+s+c_K e^{-s}$ with $c_K\to1$. The minimum of the
last two terms over all real $s$ is $1+\log c_K$. This proves the
benchmark used in Corollary~\ref{cor:sep}, namely
\[
             \kappa_K^{\pot}=\psi+2\log\psi+1+o(1).
\]

\subsection{Using only sorted records}

Between unrestricted rules and rate potentials one can require the
\emph{cumulative collection} to be a function $H$ of the current
sorted grid records. Take $H$ increasing, initially zero and one at
entry. An arrival at $1/r$ spends $r(H_{\nw}-H_{\lo})$ on its label.
Let $B_K^{\rm state}$ be the least possible maximum cumulative spend of a single
label over all words. A rate potential on the grid gives such an
$H$ by clipping $\Phi$ at one, subtracting the baseline and dividing
by $1-\Phi(0)$. Indeed each increment charged to a label is at most
$a$ times the new term at that level, divided by $1-\Phi(0)$, using
the partially increased term at the clipping step. For prior
value $u$, clipped value $v$ and full new term $v'$ this follows
from $(v-u)/v\le(v'-u)/v'$ when $u\le v\le v'$ and $v>0$.
For $v=0$ there is no increment. The automatic term above lies
on the grid, so every charge is made at the actual quote. Each label visits
a level once, and the sum of these terms is at most one at clipping.
Thus $\kappa_K\le B_K^{\rm state}\le\kappa_K^{\pot}$ by \eqref{eq:pot}.

\begin{table}[tb]
\centering
\caption{Exact corrections and reduction relative to the best rate
potential. The dash marks a state optimization not used here.}
\label{tab:prices}
\small
\begin{tabular}{@{}rcccc@{}}
\toprule
$K$ & $\kappa_K$ & $B_K^{\rm state}$ & $\kappa_K^{\pot}$ & $1-\kappa_K/\kappa_K^{\pot}$\\
\midrule
2 & $4/3$ & $4/3$ & $4/3$ & $0.0\%$\\
3 & $3/2$ & $81/52$ & $30/19$ & $5.0\%$\\
4 & $1920/1193$ & $384/223$ & $5872/3325$ & $8.9\%$\\
5 & $79293900000/46996167149$ & --- & $1606600/838299$ & $12.0\%$\\
\bottomrule
\end{tabular}
\end{table}

\begin{proposition}\label{prop:prices}
The prices in Table~\ref{tab:prices} are exact before percentage
rounding. For $2\le K\le5$ the optimal potential rate is attained
at one.
\end{proposition}
\begin{proof}
For $B_K^{\rm state}$ maximize the common terminal value under unit budgets.
Use one nonnegative unknown per noninitial safe sorted profile and
one shared terminal unknown. For each edge impose monotonicity, and
for each label along each canonical word bound the sum of its
$r(H_{\nw}-H_{\lo})$ by one. The all-zero assignment is feasible.
The rational simplex computation in \path{verify_paper1.py} gives
terminal values $3/4,52/81,223/384$. Rescaling gives the state column.

For the potential column, solve \eqref{eq:pot} at equality. Set
$u_j=1-a/j$, $h_j=aw_j/u_j^j$ and
$U_{rj}=(u_j^{j-r}-u_j^j)/a$ for $j\ge r>a$, zero below the diagonal.
Then $Uh=\ind$ and $C_K(a)=a+\sum_j u_j^j h_j$.
On $l<a<l+1$, $l=0,1$, the determinant is positive and each column
has degree at most $j-1$. Cramer's rule shows that
$(C_K(a)-C_K(1))\det U$ has degree at most
$d=1+\sum_{j=l+1}^K(j-1)$. Replacing column $j$ by ones saves
$j-1$ degrees before multiplication by $u_j^j$. Substitute
$a=l+s/(1+s)$ and multiply by $(1+s)^d$. Exact interpolation at
$s=1,\ldots,d+1$ in the program gives nonnegative coefficients
in all eight cases. Direct evaluation at one gives the table, and
$a\ge2$ costs at least two.
\end{proof}

\subsection{Fixed top-up schedules}

Consider a finite mixture of independently updated schedules at
the same rate $a$, using the sum of the accounts as the budget bound. Normalize
one account to $B=1$ initially. A purchase of weight $w$ adds $aw/j$ to $B$. The
pre-update rule raises the label's spent weight to $p_j B$ if necessary, with
$p_j\in[0,1]$ nondecreasing along the path. Write $s$ for that label's old spent
fraction. Its multiplier and new fraction are
\[
 1+(a/j)(p_j-s),\qquad p_j/\{1+(a/j)(p_j-s)\}.
\]
Here $s\le p_j$ by monotonicity. Intervening purchases only dilute the old
fraction. By induction its new fraction is at most that in an uninterrupted
single-label run, and each multiplier is at least the uninterrupted one. The same
conclusion holds for a post-update target at $j>a$, with multiplier
$(1-as/j)/(1-ap_j/j)$ and new fraction $p_j$.

Let $D_j$ be the uninterrupted account after one fresh label goes through
$K,\ldots,j$, and $D_{K+1}=1$. For $r>a$ the exact minimum unclipped multiplier
for $r$ hits is $D_r^r$, attained by completing one label at a time to $1/r$. The
same order minimizes every schedule. These words have no earlier trigger. Let
$\Delta_j=D_j-D_{j+1}$ and $m=\lfloor a\rfloor+1$. The one label has spent
$\sum_{j\ge m} j\Delta_j/a\le D_m$. Hence $\gamma_j=(j-a)\Delta_j/a\ge0$ sums to
at most one, and convexity gives
\[
 D_r^r=\left(1+\sum_{j\ge r}\gamma_j\frac{a}{j-a}\right)^r
 \le 1+\sum_{j\ge r}\gamma_j\big((1-a/j)^{-r}-1\big).
\]
This is domination on every minimal corner by geometric level masses, with unused
mass kept constant. Multiply by the initial account sizes and sum. If the summed
accounts start at $A<1$ and must reach one, the geometric potential with the same
baseline and the automatic atom does so too, at the same quoted price $a/(1-A)$.
Clipping the final purchase cannot change this necessity.

\subsection{The cost of individual arrival records}\label{sec:stakes}

A more flexible rule stores the earnings on a price row at the
instant each label arrives. It can improve finite prices, yet the
following restriction still costs a full $\log\psi$ relative to
Theorem~\ref{thm:bounds}. Here $x_j$ denotes a fixed stake.
Use a rule through rank six with per-label budget $c$ and target
one. For $j>6$ take $x_j\ge0$ and for $6<j<l$ take
$0\le\gamma_{j,l}\le1$. Put
\[
 a_l=c+\sum_{6<j<l}\gamma_{j,l}x_j<l,\qquad
 b=c+\sum_{j>6}x_j .
\]
Let $C_j$ be total earnings at $1/j$ and $U_{ij}$ its value
immediately after label $i$ visits that price, zero until then.
On this visit spend $jp$ to earn
\[
 p=\min\left\{1-\sum_{l>6}C_l,\
 \frac{x_j(1-\sum_{l>j}\gamma_{j,l}U_{il})+a_j C_j}{j-a_j}\right\}.
\]
Assign slots to labels at their first arrival at $1/6$, the sixth
already triggering. Multiply the weights of this virtual six-label
rule on $i$ by $1-\sum_{l>6}U_{il}$. Stop on full tail payment or
virtual completion. The records sum to at most the current tail
earnings, so all multipliers are in $[0,1]$. Virtual completion
supplies at least the unpaid balance. Summing
\[
 jp\le x_j\Big(1-\sum_{l>j}\gamma_{j,l}U_{il}\Big)+a_j U_{ij}
\]
over the tail, including nonnegative right sides at unvisited
levels, gives $\sum x_j+c\sum U_{ij}$ by cancellation.
The six-label rule fits the remaining budget.

\begin{proposition}\label{prop:records}
The least quoted budget $b$ in this class guaranteeing unit payment
has asymptotic form $\psi+2\log\psi+O(1)$.
\end{proposition}
\begin{proof}
Consider $r>6$ labels each completing $K,\ldots,r$. There is no
earlier trigger. A row balance from zero is bounded above by
iteration of $C\mapsto(jC+x_j)/(j-a_j)$, since the stake multiplier
is at most one. Thus necessarily
\begin{equation}\label{eq:record}
 1\le\sum_{j\ge r}x_j\,\frac{(1-a_j/j)^{-r}-1}{a_j},
\end{equation}
using the limit at zero. An allowance for upward rounding by
$1/Q$ per visit can be included by adding $j/Q$ to each stake
in the upper estimates and the quote. We still have
$a_j\le c+\sum_{6<i<j}x_i$.

Suppose $b\le2\psi$, as larger budgets suffice for the lower
bound. Write $X=\log K$, $R=\lceil X^4\rceil$, $\nu=1+4\psi/R$.
Sum \eqref{eq:record} with weights $1/r$ for $r\ge R$.
For $j\ge R$, $u=a_j$, we have $-\log(1-u/j)\le\nu u/j$.
Extending the increasing right sum to $1\le r\le j$, the column
without its stake is bounded by
\[
 \int_0^1\frac{e^{\nu u t}-1}{ut}\,dt+\frac{e^{\nu u}-1}{ju}
 \le C\,\frac{e^u}{(1+u)^2}.
\]
The last rectangle bounds the Riemann error. Use the mean value
theorem for $u\le1$. Otherwise the two halves of the integral are
at most $\nu e^{\nu u/2}$ and $2e^{\nu u}/(\nu u^2)$, and
$(\nu-1)u=o(1)$ uniformly. Integrate the increasing majorant
$4C e^u/(2+u)^2$ over disjoint intervals of lengths $x_j$
starting at $c+\sum_{6<i<j}x_i$. Splitting at $b/2$ gives
\[
 (1-o(1))X\le O(1)\int_0^b\frac{e^u}{(2+u)^2}\,du
 \le O(1)\frac{e^b}{(2+b)^2}.
\]
Taking logarithms first gives $b\ge\psi-O(1)$, then
$b\ge\psi+2\log\psi-O(1)$.

For attainment take $c=6$, spending unit weight on each head
level until the virtual target is paid, clipping the final purchase.
Set $\gamma_{j,l}=\ind_{\{2j\le l\}}$ and now take $R>12$ a
sufficiently large fixed integer. For $K>2R$ use $x_j=1$ on
$6<j\le R$, then $x_j=A(j)-A(j-1)$ with one extra unit at $K$,
where
\[
 A(t)=\log\log t+2\log\log\log t+C_R,\qquad A(R)=R .
\]
Thus $b=A(K)+1$. Since
$0<A'(t)=(1+2/\log\log t)/(t\log t)<1$, rates are nondecreasing
and at most $\max(6,\lfloor j/2\rfloor)<j$.

It suffices to verify \eqref{eq:record} on a window
$r\le j\le J_r<2r$. Indeed, at an unpaid rank-$r$ trigger every
window row has at least $r$ visits and all subtractions come
from rows outside the window. With $E$ their total earnings,
each multiplier is at least $1-E$. The unclipped recurrence now
gives window earnings at least $1-E$, a contradiction.
For $6<r\le R$ the single term $j=r$ suffices by
$(1-u/r)^{-r}\ge1+u$. Otherwise put $B=a_r$ and
$J_r=\min(K,r+\lfloor r/B\rfloor)$. Each factor multiplying a stake
is at least $(e^{B-1}-1)/B$, since $r/j\ge1-1/B$, $a_j\ge B$ and
$(e^{ut}-1)/u$ increases in $u$ for $t\ge0$.
If the window reaches $K$, its extra unit suffices. Otherwise at
least $r/B$ stakes are each at least $1/(2r\log(2r))$ by integration
of $A'$. We need $e^{B-1}-1\ge2B^2\log(2r)$. For $R<r<2R$ this
follows from $B=\lfloor r/2\rfloor$. Above that range set
$u=\log\log\lfloor r/2\rfloor$. Then $B=A(\lfloor r/2\rfloor)$,
$e^B=e^{C_R}u^2\log\lfloor r/2\rfloor$, $B\le(3+C_R)u$ and
$\log(2r)\le2\log\lfloor r/2\rfloor$. Since $C_R\to\infty$, one
large fixed $R$ works throughout.
\end{proof}

\paragraph{Signed transfers.}
There is a useful extension of the finite certificate in which a
negative transfer can increase a stake multiplier above one.
Proposition~\ref{prop:records} used the bound one.
Let $c$ be a core budget for ranks through $s$ and $x_j>0$ base stakes for $j>s$.
For $s<t<j$ take $\gamma_{tj}\le1$, and take $0\le\gamma_{0j}\le1$. Require
\[
 0\le a_j=c\gamma_{0j}+\sum_{s<t<j}x_t\gamma_{tj}<j .
\]
Use the record $U_{ij}$ of cumulative row-$j$ earnings $C_j$ just after label
$i$'s arrival. Write $C=\sum_{j>s} C_j$. The exact unrounded earnings at a new
row-$j$ hit are
\[
 p=\min\left(1-C,\ \frac{x_j(1-\sum_{\ell>j}\gamma_{j\ell}U_{i\ell})+a_j C_j}{j-a_j}\right).
\]
Spend $jp$, update and record. Scale the core weights on label $i$ by
$1-\sum_{\ell>s}\gamma_{0\ell}U_{i\ell}$. All factors are nonnegative since
$\sum U_{i\ell}\le C\le1$, with unvisited entries set to zero. A negative
coefficient adds weight. No row-sum condition is necessary. Stop spending at
$C=1$ or on virtual core completion. In the latter case the scaled core earns at
least $1-C$. The bound
\[
 jp\le x_j(1-\sum_{\ell>j}\gamma_{j\ell}U_{i\ell})+a_j U_{ij}
\]
holds even with clipping. Summing, including nonnegative right sides for
unvisited prices and the scaled core budget, cancels each $U_{ij}$ by definition
of $a_j$. This gives $c+\sum x_j$ per label.

For a trigger $r>s$ select \emph{the same $r$ triggering labels} in each row
$j\ge r$. Index just these labels backwards within each row, giving positions
$h=1,\ldots,r$. For a nonnegative array $z_{jh}$ of total mass one, let
$A_t^+(h)$ and $A_t^-(h)$ sum respectively the largest and smallest $h$ entries
of row $t$. A sufficient test is
\[
 (j-a_j)z_{jh}\le
 x_j\left(1-\sum_{t=r}^{j-1}\gamma_{tj}A_t^{\operatorname{sgn}(\gamma_{tj})}(h)\right)
 +a_j\sum_{q<h}z_{jq},                                         \tag{ST}\label{eq:transfer}
\]
with zero terms ignored. Suppose the target has not been earned at the trigger.
The core has not completed and $C<1$, so the payment equations were unclipped. In
each selected equation retain only earlier selected payments in the positive
$a_jC_j$ term. Multiply by $z_{jh}/x_j$ and move all record terms to the payment
side. A selected row-$j$ payment at position $h$ occurs in precisely $h$ of the
selected labels' row-$j$ records in each contributing row $t$. Its added
coefficient is bounded above by the signed sum in \eqref{eq:transfer}. The
remaining coefficient is $((j-a_j)z_{jh}-a_j\sum_{q<h}z_{jq})/x_j$. Thus its
total coefficient is at most one. An unselected payment has only record
coefficients, at most one by total mass and $\gamma\le1$. Summing yields
$1\le C$, a contradiction. At fixed tail debits and stakes, increasing core
credit only helps \eqref{eq:transfer} while $a_j<j$, directly by moving the $a_j$
terms to the right. A fixed common set of $h$ labels alone allows every
contributing row to put its largest $h$ entries on those labels under free
permutations. Improving the positive-debit bound by ordering therefore needs more
than that cardinality fact.

\section{Certified finite-dimensional bounds and an anytime test}\label{sec:practical}

We prove Theorem~\ref{thm:practical}. The three parts of the
calculation have different roles. A stopping rule certifies the
threshold one may use. A tree gives a lower bound on any valid
correction. Minimizing \eqref{eq:pot} gives an independent benchmark.

\subsection{Splitting the budget by arrival order}\label{sec:ordinal}

A rule of size $j$ covers triggers at ranks at most $j$. Project the word onto
those prices. Renumber labels at their first $1/j$ arrivals. At the $j$-th
distinct label the word would already trigger, so a rule proved with $j$ labels
works in a larger family. This is the projection used in \TGD, Proposition~5.12.

For $j\ge8$ fix nonnegative numbers $p_{j,1},\ldots,p_{j,j}$ summing to at least
one. Take a copy of the size-$t$ rule for each $1\le t<j$, on the full projected
word through the trigger. Use the following rule for the label of ordinal $h$ at
price $1/j$,
counting from the beginning.

\begin{enumerate}
\item At that arrival pay weight $j p_{j,h}$.
\item On all later crossings of this label use the weights of the size-$t$ copies
multiplied by $p_{j,t+1}$ for $h\le t<j$. The other copies charge it zero. Every
copy processes its own projected word regardless of multipliers.
\end{enumerate}

Suppose the trigger has rank $r\le j$ and $n$ labels have arrived at $1/j$ by
then. Direct earnings are $\sum_{h\le n}p_{j,h}$. If $n<j$, then $r\le n$, and
for \emph{each} $n\le t<j$ every participating label of the $t$-copy has ordinal
at most $n$. Consequently all of its virtual earnings are paid with the same
multiplier $p_{j,t+1}$. Its projection contains the trigger, so induction gives
the missing $\sum_{h>n}p_{j,h}$. All other earnings are nonnegative. This proof
includes extra labels and arbitrary changes of arrival order between prices. The
set of labels in an initial segment at $1/j$ is used simultaneously across all
smaller ranks.

With uniform budgets $B_t$ the per-label sufficient condition is
\[
  B_j\ \ge\ j p_{j,h}+\sum_{t=h}^{j-1} B_t p_{j,t+1}
  \qquad (1\le h\le j).                                      \tag{A}\label{eq:reserve}
\]
It holds for prefixes too. Once the $(t+1)$-st label arrives, its direct payment
funds the entire share assigned to the size-$t$ copy. The new label therefore
needs no reserve for that copy. This is why the rate of spending can grow with
the arrival number. Equating successive right sides gives
$p_{j,h}=(1-B_h/j)p_{j,h+1}$.

\subsection{Elementary rules and the seven-label graph}

For size one pay one. For sizes two through six the supplied
tables use the exact corrections,
\[
 (B_1,\ldots,B_6)=
 \left(1,\frac43,\frac32,\frac{1920}{1193},
       \frac{79293900000}{46996167149},\kappa_6\right).
\]
Give each virtual label unit budget and start with amount $1/B_t$ due. A listed
transition gives the weight (through five) or fraction of current budget retained
(six), and the next row. An absent transition pays the entire remaining label
budget and terminates the rule. At each next label with price $1/r$, subtract
$w/r$ from the amount due and $w$ from its budget. The exact recursion checks
$0\le w\le b_i$ for current budget $b_i$, nonpositive due on termination, and
absence of a trigger on every continuing edge. It explores every next label,
using the first unused slot for a new name. This is exhaustive because the order
of naming is fixed only on arrival. Induction over the remaining crossings proves
the claim. Multiplication by $B_t$ gives target one.

\paragraph{Seven labels.}
The table \path{seven.txt} uses the fraction of the \emph{amount due} retained
after a move. It is a directed acyclic graph with root the last line, numbered
from zero. Its certified uniform budget is
\[
 B_7=18258899343661673258304/10^{22}.
\]
The search reused policies at nearby normalized budget vectors.
The certificate evaluates the resulting graph afresh by exact
backward induction. In particular $B_7$ is a feasible quote,
strictly above the sharp price $1/g_7$ in \eqref{eq:seven}.

Keep slots in increasing order of the last denominator $m_i$, with 8 for an
unused label. New labels use the first such slot. In slot $i$ the next price is
$1/r$ where $r=m_i-1$. A dot pays $r$ times the amount due and terminates.
Otherwise read the triple (child row, insertion slot, $p$), taking a run of equal
signs to refer back to the first preceding triple. Set $f=p/10^6$, pay $r(1-f)$
times the amount due and retain fraction $f$ of that amount. The child
permutation first swaps the moving slot with the slot supplying the triple, then
moves the label by swap to the first slot of its old denominator. Decrease that
denominator to $r$ and insert the label at the indicated position in its new
equal-denominator group, shifting intervening slots. The two swapped slots must
have equal old denominators.
The insertion must preserve the sorted profile.

For unit due, let $v$ be the child's vector of cost bounds pulled back by this
permutation. The required vector on the edge is
\[
                 r(1-f)e_i + f v .                              \tag{E}\label{eq:dag}
\]
For a dot use $r e_i$. The verifier checks all seven moves, validates the new
state and lack of an earlier trigger on each continuing edge, rounds
\eqref{eq:dag} componentwise up to units $1/Q$, $Q=10^{22}$, and takes the
coordinatewise maximum. Children have strictly smaller row numbers. Thus
induction proves the budget bound, while the recursion for due proves collection
by the trigger. The state includes both row and denominator tuple. One row may
require different cost vectors at different profiles.

\subsection{Aggregation, rounding and the decision rule}

Use $B_t$ rounded up to the grid $1/Q$ for $t\le6$ when building larger rules.
Start $w_j=Q$, then set $w_h=\lfloor w_{h+1}(1-B_h/j)\rfloor$ in descending
order. Set $P_{j,h}=\lceil Qw_h/\sum_u w_u\rceil$ and $p_{j,h}=P_{j,h}/Q$. The
verifier checks positivity and total mass, then sets $B_j$ to the maximum of the
required outlays in \eqref{eq:reserve}, rounded up to a multiple of $1/Q$. It
checks $B_j\le j$.

There is no need to run exponentially many copies. On each label maintain
incoming integer amounts $x_j$, initially $x_K=Q$ and otherwise zero. When this
label has ordinal $h$ at price $1/j$, $j\ge8$, earn
$\lceil x_j P_{j,h}/Q\rceil/Q$ and add $\lceil x_j P_{j,t+1}/Q\rceil$ to $x_t$
for $h\le t<j$. For each elementary size run a single virtual rule and multiply
its charges on this label by $x_t/Q$. This amount is frozen by the time its first
token is due. With no ceilings this sums the contributions of all copies by
linearity. With ceilings each coefficient can only grow, so earnings still
suffice.
All copies of a given size process the same projected history.
Update the arrival count or virtual elementary rule even at zero
incoming mass.

For a label, charge the remaining future rules their reserves $B_t x_t/Q$. Each
update removes the old reserve at $j$. By \eqref{eq:reserve} the new charges and
reserves increase the total outlay including reserves by at most
\[
              (j+\textstyle\sum_{t=h}^{j-1}B_t)/Q\le j^2/Q
\]
from rounding. Each label has at most one update per row. Thus
the per-label budget is
\[
 b_K=\begin{cases}
 B_K,&K\le7,\\
 B_K+K^3/Q,&K\ge8 .
 \end{cases}
\]
The schedule takes $O(K^2)$ integer operations and space.
The function returned by \path{stopping_rule(K)} accepts each expanded crossing
$(i,j)$ through first entry and returns its weight. This implementation
uses $O(K^2)$ storage and $O(K)$ integer operations per crossing,
plus the fixed tables.

\paragraph{Testing without simulating the weights.}
Maintain the next unhit denominator $d_i$, initially $K$, and counts
$N_j$, initially zero. At an observation $x$ on label $i$, while
$d_i>0$ and $d_i x\ge K b_K/\alpha$, set $j=d_i$, decrease $d_i$
by one and increment $N_j$. Reject permanently as soon as $N_j=j$.
These are precisely the first crossings of the running maxima, so
the decision is equivalent to the event in Theorem~\ref{thm:practical}.
The guarantee follows from Section~\ref{sec:game}. The procedure
uses $O(K)$ additional storage after setup and $O(1+\text{new hits})$
comparisons per observation. Over the entire stream there are at
most $K^2$ new hits. The decision procedure needs no rule graphs.

For instance, from the directory of \path{verify_paper1.py} the following monitors
$200$ streams at level $1/20$. Supply nonnegative rational observations
in time order, including time zero, with labels numbered from zero.
\begin{verbatim}
from fractions import Fraction
from verify_paper1 import anytime_simes

update = anytime_simes(200, Fraction(1, 20))
for i, x in observations:
    if update(i, x):
        break  # reject the global null
\end{verbatim}
At a common time one may read the decision after all updates.
Decreases and repeated observations leave the counts unchanged.
The printed upper endpoints also give conservative corrections.

\subsection{A dual lower bound for separate reserves}

\begin{proposition}\label{prop:floor}
At $K=200$, every recursive certificate of form \eqref{eq:reserve} using the same
seven elementary budgets has price at least \emph{3.4943175390723}. Even
replacing the whole base by optimal rules in every dimension through \emph{23},
then using \eqref{eq:reserve} at each larger size, requires at least
\emph{3.3071614497744}.
\end{proposition}
\begin{proof}

The class considered here certifies each size with \eqref{eq:reserve}, allowing
any nonnegative split of total at least one. For the children suppose $L_t$ are
lower bounds on the budgets that can be quoted. Put $L_0=0$, $s_0=0$, and at size
$j$ define
\[
 \lambda_h=(1-L_{h-1}s_{h-1})/j,\qquad
 s_h=s_{h-1}+\lambda_h,\qquad 1\le h\le j .
\]
When $\lambda_h\ge0$, multiply \eqref{eq:reserve} by $\lambda_h$ and sum. The
coefficient on $p_{j,h}$ is at least $j\lambda_h+L_{h-1}s_{h-1}=1$. Hence
$B_j\ge1/s_j$. On the grid of step $1/Q$ round every $L_t$ down, round the
successive $s_h$ up, and store $1/s_j$ rounded down. The map
$s\mapsto 1/j+(1-L_{h-1}/j)s$ is increasing. The code checks $L_{h-1}<j$ and
$L_{h-1}s_{h-1}<1$ even with the upper bound on $s_{h-1}$. For a free choice of
elementary rules, their budgets must dominate the martingale lower bounds proved
next, by Section~\ref{sec:game}. The two runs initialize $L_1,\ldots,L_7$ with
the fixed quotes, or $L_1,\ldots,L_{23}$ with the exact values through six and
the forcing bounds thereafter. The resulting downward bounds are the displayed
numbers. They exclude $3.30$ under separate child reserves. A justification for
sharing reserves would require a different inequality.
\end{proof}

\subsection{Forcing trees in the initial dimensions}

A coordinatewise increase of a root vector is implemented by adding the same
nonnegative vector everywhere on its subtree. Sorting a root permutes that entire
subtree. The coordinates in the lower recursion use units $1/U$ with $U=10^{17}$.

\paragraph{Seeds.}

For dimensions two through six each leaf record is an axis vector and an internal
record is a rational mixture of two earlier records. The verifier computes all
root vectors as conditional means, checks the starting sum and walks the branches
keeping componentwise maxima. Every leaf must pass the rank test. Together with
the elementary rules this proves equality through six. The size-one root is $1$.

For sizes seven through eleven the files \path{7.seed} through
\path{11.seed} store the selected acyclic graphs. The following
checks suffice to interpret them as forcing trees.

\begin{itemize}
\item State $m$ starts at $(k+1,\ldots,k+1)$, meaning no required prior marks. An
entry $m_i\le k$ means that $i$ has already hit at least $1/m_i$. Actual maxima
may be larger.
\item A two-field line $(i,r)$ puts $\lceil U/r\rceil/U$ on axis $i$. At $r=1$
this always wins. Otherwise the verifier requires $m_i=r+1$ and checks the
rank-$r$ trigger after recording the new mark.
\item A six-field line $(i,r,l,h,s_l,s_h)$ also requires $m_i=r+1$. In each child
vector remove its source coordinate $s_l$ or $s_h$ and insert it at $i$,
relabeling the child accordingly. The intervening slots, including both ends, are
checked to have the same recorded denominator $r$ after the new mark. Thus both
calls are valid from this updated history. Children are earlier lines, and a
reused internal line must have the same history.
\item Write $A,B$ for the permuted child roots in integer units and
$y=\lceil U/r\rceil$. If $A_i\le y$ use $A$ with coordinate $i$ padded to $y$.
Otherwise if $B_i\ge y$ use $B$. In the remaining case mix with probability
$(y-B_i)/(A_i-B_i)$ on $A$, and round every coordinate of the mean upwards. In
all cases the parent has the new mark before revealing the child. Both
deterministic and mixed steps are martingale steps with the padding described
above.

\end{itemize}
Induction from the leaves proves the unit event. All slots and line numbers are
zero based and the last line is the root.

\subsection{Remembering intermediate hits after a loss}\label{sec:loss}

In a single-trial lottery a block of $m$ labels either enters a winning tree or
leaves a record at $1/k$. The following version offers several successive
opportunities to enter a different continuation. For example, losing after a
block has reached $1/j>1/k$ leaves a mark useful toward a rank-$j$ trigger. The
tree can use this even when the entire family never reaches $1/k$.

Fix a dimension $k$ and integer grid
\[
 a_0=0<a_1<\cdots<a_H=k,\qquad
 H=\min(k,120),\qquad a_i=\left\lfloor(ki+\lfloor H/2\rfloor)/H\right\rfloor .
\]
A state $(d,j)$, $0\le d<j\le H$, has $a_d$ retired labels already marked at
$1/a_j$ or higher. A tree for this state uses only the remaining $k-a_d$ labels.
Its guarantee takes these prior marks into account. Start at $(0,1)$. We build
states by descending $d$.

Choose $d<e\le H$, and set $m=a_e-a_d$. The first $m$ active labels are the new
block. Specify the winning continuation in one of two ways.

\begin{enumerate}
\item \emph{Direct completion.} Take $e=j$, $z=a_j$, and on success put $1/z$ on
every block label and zero elsewhere. Together with the retired labels this
triggers rank $a_j$.
\item \emph{A previously certified tree.} Take $m\le n\le k-a_d$, $n<k$, with
descending root $v^{(n)}$ from the available dimensions. Let
$A=\sum_{i=1}^m v_i^{(n)}$, $z=m/A\le k$. On success run this tree on the first
$n$ active labels, zero elsewhere, randomly permuting its first $m$ coordinates.
The block mean per coordinate before this reveal is $1/z$.

\end{enumerate}
Set $r$ to the least index at least $j$ with $a_r\ge z$. Require $e<r$ for the
second choice. From stage $H$ proceed down to $r$. At stage $\ell>r$ advance with
probability $a_{\ell-1}/a_\ell$, and on failure enter $(e,\ell)$ on the remaining
labels with zero on the block. At $r$ succeed with probability $z/a_r$, otherwise
enter $(e,r)$ in the same way. For direct completion this last failure has
probability zero.

Take conditional means of the indicated subtree roots at all stages. Conditional
on reaching stage $\ell$, the residual chance of success is $z/a_\ell$. On every
failure the block receives zero, hence each block label has \emph{current capital
$1/a_\ell$} before the outcome of this stage. Consequently on failure $a_e$
labels are marked at $1/a_\ell$, since $\ell\ge j$ and the previous $a_d$ labels
had at least that price. This justifies the child state. Success gives the unit
event in either case. The induction terminates because every positive-probability
loss increases $d$, and success uses a smaller dimension or a terminal node.

Before padding, the starting vector has $m$ entries $1/k$. On the remaining coordinates it is
\[
 \frac{zX+(a_r-z)Y+\displaystyle\sum_{\ell=r+1}^H
              (a_\ell-a_{\ell-1})V_{e,\ell}}{k}.                  \tag{M}\label{eq:memory}
\]
Here $X$ is the winning suffix padded with zeros, $Y=V_{e,r}$ if needed, and
$V_{e,\ell}$ is the already certified active root for that loss. The coefficients
come from multiplying the stage probabilities. This overlaps the suffix with the
winning tree and with \emph{all} the possible loss trees. Each child uses its own
fixed relabeling of the active suffix.

The program writes $z=p/q$ with $p=mU,\ q=\sum_{i\le m} Uv_i^{(n)}$ for a tree,
or $p=a_j,\ q=1$ for direct completion. For integer entries $x,y$ of $X,Y$ and
entry $w$ of the sum in \eqref{eq:memory}, the stored coordinate is
\[
 -\left\lfloor\frac{p(y-x)-q(a_r y+w)}{kq}\right\rfloor .
\]
The block entries become $\lceil U/k\rceil$. Each full vector is sorted only
after this padding. The cached suffix sums are integer vector additions. The
verifier checks the action conditions at every state used to form a root. The
descending scalar recursion chooses actions by approximate total cost in integer
units. For a winning tree of integer sum $T$, a loss estimate $g$ at $(e,r)$ and
weighted later-loss sum $R$, its score before dividing by $k$ is
\[
 R+a_r g+\lfloor (T-g)p/q\rfloor .
\]
Direct completion uses $R+mU$. Check direct completion first and then eligible
candidates by increasing $e$ and $n$, keeping the first minimum and rounding the
result divided by $k$ up for the next search. The score selects the action. The
upward-rounded vector
recursion certifies its cost. The available dimensions after 11 are 12 through
23, then the terms below $1000$ of the sequence
$n_0=23$, $n_{i+1}=\lfloor(106n_i+50)/100\rfloor$, together with the sizes in
Table~\ref{tab:practical}.
The reciprocal of each certified root sum is a lower bound on
$\kappa_k$ by Section~\ref{sec:game}.

\begin{remark}[Choice of the winning prefix]
At a fixed state and block size, freeze the winning tree and the loss
continuation at each price. One can take the cost of a loss to be nondecreasing
in the denominator by allowing any stronger record to use a tree for a weaker
record. If the success cost is $C$ and the resulting step function of loss costs
is $G$, the unpadded total times $k$ equals
\[
             zC+\int_z^k G(t)\,dt .
\]
Indeed on the interval ending at $a_\ell$ the loss tree uses index $\max(j,\ell)$
whenever needed. This expression is concave in $z$ on the common feasible range.
Replacing the largest $m$ entries by any subset only increases $z$. Provided the
prefix choice is feasible, the endpoints to compare are that choice and $z=k$,
the latter costing $C$ with no ladder gain. One can always realize cost $C$ by
simply using the winning tree.

The same argument tests a mixture of feasible winning continuations with the same
$m$ and loss schedule. Let their success costs and block capitals be $C_i,A_i$,
and let the conditional mixture on success use probabilities $\alpha_i$. Put
$z_i=m/A_i$, $A=\sum_i\alpha_i A_i$, $\eta_i=\alpha_i A_i/A$. Then
\[
 z=\sum_i\eta_i z_i,\qquad z\sum_i\alpha_i C_i=\sum_i\eta_i z_i C_i .
\]
Concavity of the loss integral makes the combined cost at least the smallest
individual cost. This argument concerns the unpadded scalar objective with a
common monotone schedule, and leaves open changes to future dimensions from a
different root profile. The vector certificates use explicit prefix choices and
do not require monotonicity of the search scores.
\end{remark}

\subsection{Global isolation of the potential minimum}\label{sec:isolate}

We finish the proof of Theorem~\ref{thm:practical} by deriving
the benchmark column. Write $u_j=1-a/j$ in \eqref{eq:pot}.
For efficiency we rescale the unknowns used for the small
dimensions in Proposition~\ref{prop:prices} by an additional $1/j$.
On $m\le a\le m+1$ put $d_j=\sum_{t=0}^{j-1}u_j^t$, and for $j>m$ set
\[
 \begin{gathered}
 h_K=1/d_K,\qquad
 h_j=\frac{\sum_{l>j}u_l^{l-j-1}h_l}{d_j}\quad(m<j<K),\\
 P_{K,m}(a)=a+\sum_{j>m}j u_j^j h_j.
 \end{gathered}\tag{P1}\label{eq:branch}
\]
Substitute $h_j=aw_j/(j u_j^j)$ and subtract consecutive equalities to obtain
\eqref{eq:branch}. Indeed the diagonal term in row $j$
is $d_jh_j$ and the differences of the higher-column terms
give $u_l^{l-j-1}h_l$. Thus $P_{K,m}=C_K$ in the open branch. The denominators
are positive through the endpoints, giving the closed-branch extensions including
the limit at zero. At integer $j$ only $j u_j^j h_j$ is lost. Its derivative
vanishes for $j\ge2$, and at one the derivative jumps upwards by $h_1(1)>0$.

For $K=6,7,8,10$ the exact optimum is $P_{K,1}(1)$. In particular the fraction
for seven is $5171044665979108/2404929966092225$. For the remaining rows it is
$P_{K,m}(a_*)$ for the unique stationary point in the open interval in
Table~\ref{tab:rates}, $m$ its lower endpoint's integer part.

\begin{table}[tb]
\centering
\caption{Isolating intervals for the optimal rate. The other four
sizes in Table~\ref{tab:practical} have optimal rate one.}
\label{tab:rates}
\small
\begin{tabular}{@{}rrr@{}}
\toprule
$K$ & Left endpoint & Right endpoint\\
\midrule
20 & 1.4927542541817 & 1.4927542541818\\
50 & 1.8644645985145 & 1.8644645985146\\
100 & 2.0816583090837 & 2.0816583090838\\
200 & 2.4041731303228 & 2.4041731303229\\
500 & 2.7558772106759 & 2.7558772106760\\
1000 & 3.0077806877982 & 3.0077806877983\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{A bound on a complex circle.}
We use 48 real sample enclosures and one circle bound on each
unit branch. The certificate uses only integer arithmetic.

Write $c=m+1/2$. On $|a-c|\le1$, $|u_j(a)|\le u_j(c-1)$, and
\[
 |d_j(a)|\ge d_j(c)-\{d_j(c-1)-d_j(c)\}=2d_j(c)-d_j(c-1).
\]
Indeed expansion about $c$ gives alternating Taylor coefficients with nonnegative
absolute coefficients, since $u_j(c)>0$. The verifier proves the last bound
strictly positive for every denominator used. Hence \eqref{eq:branch} is analytic
on a neighborhood of the disk. Replacing all numerator powers by their majorants
at $c-1$, denominators by those positive lower bounds, and the leading $a$ by
$c+1$ gives a computable upper bound $M$ on $|P_{K,m}|$.

For the circle bound and the real nodes, the verifier uses outward rounding with
scale $10^{46}$. For a rational argument $a=A/B$, put $v=jB,\ u=v-A$. Compute
$d_j=(v^j-u^j)v/(v^j A)$ by integer powers, using $j$ at zero. Sequentially add
each $h_j$ to the numerator for $j-1$, then multiply by $u/v$ before each further
addition to a lower index. All such factors are nonnegative. On the circle use
$A=2m-1,B=2$ and replace $(u,A)$ by $(u-2,A+2)$ for the center calculation. Every
division rounds down for a lower endpoint and up for an upper endpoint.

\paragraph{Interpolation error.}
In local coordinate $x=a-m$, let $N=48,\ n=N-1$, $I$ be the degree-$n$
interpolant at $i/n$, $0\le i\le n$, and $\omega(x)=\prod_{i=0}^n(x-i/n)$. On the
bounding circle the opposite pairs of nodes give
\[
 |\omega|\ge D_0=\prod_{i=0}^{N/2-1}\{1-(1/2-i/n)^2\}.
\]
For $x\in[q/n,(q+1)/n]$, bounding each factor by its larger endpoint magnitude
gives product at most $(q+1)!(n-q)!/n^N\le W=n!/n^N$. Each individual bound is at
least $1/n$. Omitting one or two factors thus gives $|\omega'|\le NnW$,
$|\omega''|\le N^2n^2W$.

By residues and continuity at nodes the interpolation remainder is
\[
 P_{K,m}(m+x)-I(x)=\frac{1}{2\pi i}
 \int_{|\zeta-1/2|=1}
 \frac{P_{K,m}(m+\zeta)\omega(x)}{\omega(\zeta)(\zeta-x)}\,d\zeta .
\] The circle has radius one and $|\zeta-x|\ge1/2$. Differentiating once and
twice gives the common absolute error bound for $I'$ and $I''$
\[
 E=\frac{MW}{D_0}\left(2N^2 n^2+8Nn+16\right).
\]
For instance the three terms for the second derivative come from the second
derivative of $\omega$, the cross term and the second derivative of the
reciprocal.

\paragraph{Global signs in the Bernstein basis.}
The cardinal polynomial for node $i$ is
\[
 \frac{(-1)^{n-i}\binom ni}{n!}
 \prod_{j\ne i}\{(n-j)x-j(1-x)\}.
\]
Multiplying these factors and dividing the coefficient of $x^s(1-x)^{n-s}$ by
$\binom ns$ gives its Bernstein coefficients. We form interval coefficients of
$I$ by signed linear combination of the node enclosures. First derivatives use
$n$ times successive differences, then $n-1$ for the second derivative. Bernstein
polynomials take values between the least and greatest coefficients since their
basis is nonnegative and sums to one. On a piece we verify either $I'<-E$, $I'>E$
or $I''>E$. If needed, subdivide by repeated midpoint averages of adjacent
coefficients, taking the two outside diagonals, the Bernstein restriction formula
obtained by the binomial expansion. Each half is multiplied by $2^n$ to keep
integers, as is the error bound. In the new local coordinate derivative errors
also shrink by the length or its square, so retaining the full error bound is
conservative.

It follows that every zero of the true derivative within a branch has positive
second derivative. This includes subdivision boundaries, and applies on both
sides of an integer with zero derivative. Continuity away from one and the upward
jump there rule out a positive-to-negative crossing. The global test covers the
unit branches from zero up to the ceiling of the certified candidate price.
Higher rates are excluded by $C_K(a)\ge a$.

\paragraph{Local test and value.}
Let $P$ denote the corresponding branch.

The verifier checks the one-sided signs at one for the corner optima. Otherwise
for the bracket $(l,r)$ it checks $P'(l)<0<P'(r)$ and $P''>0$ on the closed
bracket. Thus this minimum is unique and global. Convexity on the bracket gives
\[
        P(l)+(r-l)P'(l)\le P(a_*)\le P(l).
\]
The interval recursion uses units $10^{-24}$ for values and two derivatives. The
power update $p\mapsto p u_j$ has derivatives $p'u_j-p/j$ and $p''u_j-2p'/j$,
with power signs $+,-,+$ allowing zero. Products use the product rule. For
$z=x/y$ with $y=d_j>0$ it encloses $z$, then $(x'-zy')/y$, then
$(x''-2z'y'-zy'')/y$. Every endpoint uses directed integer division, taking the
appropriate extremes when signs vary. At one the rational triangular equations
themselves give the value. These local checks and the global strict sign tests
specify the algebraic minima without a numerical optimizer.

Taking the outward endpoints in Table~\ref{tab:practical} and
rounding $100(1-b_K/x)$ down to two decimals, with $x$ the
internal lower endpoint for $\kappa_K^{\pot}$, completes the proof.

\section{Strict monotonicity and enlargement of the rejection region}
\label{sec:corners}

In arguments about physical first entry a tree is stopped at the first node at which its
records enter $\sims$, unless specified otherwise. Stopping preserves
the root cost. When a tree is stored with shared subtrees, we
\emph{unfold it first}, retaining a distinct copy for each path of
arrival. Discard branches of probability zero. This convention is
essential when changing a leaf with a particular history.

\subsection{First entry and the dimension step}

\begin{lemma}[First entry]\label{lem:entry}
In an optimal tree in dimension $k$, the vector at first entry is
$e_i/r$ for some $i,r$, and $r$ is the sole triggering rank. When
$r=k$, coordinate $i$ was strictly below $1/k$ at every earlier node.
\end{lemma}
\begin{proof}
Run an optimal rule and consider the first purchase clearing the
deficit. Just before it every budget is positive by
Lemma~\ref{lem:tight}. Just afterwards $b\cdot v=0$. Only the
purchasing label $i$ can have positive value, and its value must
equal the quoted $1/r$ by zero slippage. If the simulated word
were still nonterminal, no other label could help, since a zero
of a nonnegative martingale is absorbing. Label $i$ would have to
reach a strictly higher price with conditional probability one.
Stopping there contradicts its present conditional mean. Thus the
purchase triggers entry. It changes just the count at $1/r$.
All lower crossings of $i$ in this jump have already been processed,
there is no overshoot and all other values are zero. This proves
uniqueness also for the physical records. For $r=k$ this is the
first visit of $i$ to the lowest level.
\end{proof}

\begin{proposition}[Strict monotonicity]\label{prop:strict}
For any stopped optimal tree in dimension $k$, let $P_k$ denote its
probability of triggering rank $k$ alone. Then $P_k>0$ and
\[
        g_{k+1}\le g_k-\frac{P_k}{k(k+1)^2}<g_k\qquad(k\ge1).
\]
Consequently $\kappa_K>\kappa_{K-1}$ for every $K\ge2$.
\end{proposition}

\begin{proof}
For $k\ge2$ the restricted statistic $\max_{r<k}r v_r^*$ has joint
constant $\kappa_{k-1}$ in dimension $k$ by \TGD, Proposition 5.12.
Permuting and scaling the tree by $k/g_k$ shows
\[
                  1-P_k\le g_k\kappa_{k-1}=g_k/g_{k-1}.
\]
The same estimate applies directly to the final records of an
untruncated optimizer. Thus each strict step into $k$ supplies
positive probability for the next one. Start with $P_1=g_1=1$.

Suppose $P_k>0$. Stop at the first crossing of $1/k$ by any label.
There are no earlier useful records, so each subtree rooted there
costs at least $g_k$. Their average cost is $g_k$ by optional
sampling. Hence each is optimal. \emph{Choose one whose conditional
probability of sole rank $k$ is at least $P_k$}, which exists by
averaging. Call this probability $P'$ and relabel a hitting coordinate
as 1, so its root value $c_1$ is at least $1/k$.

Put $h=1/(k+1)$. Lower every sole-rank-$k$ leaf $e_i/k$ of the
chosen tree to $h e_i$, recomputing all conditional means. At any
earlier node the decrease in coordinate $i$ is $1/k-h$ times the
conditional probability of a changed descendant with that label.
Whenever it is positive, Lemma~\ref{lem:entry} implies that the old
coordinate was below $1/k$. No earlier grid crossing is lost on
\emph{any} continuation. The modified tree therefore forces Simes
or all $k$ records at least $h$, at cost $g_k-P'(1/k-h)$.

Use the original tree on labels $1,\ldots,k$ with probability
$p=h/c_1$, and the modified tree on $2,\ldots,k+1$ otherwise,
padding the absent label by zero. Before this split the first
coordinate equals $h$, so even on the second branch the added
alternative forces rank $k+1$. The cost is
\[
 g_k-(1-p)P'(1/k-h)
 \le g_k-\frac{P_k}{k(k+1)^2}
\]
since $p\le k/(k+1)$. This closes the induction.
\end{proof}

\subsection{A criterion for deterministic admissibility}

Call $x_1\ge\cdots\ge x_K\ge0$ a strict corner if $x_i<1/i$ for all
$i$. We seek $g(x)<g_K$ for $\sims(x)$ of Section~\ref{sec:game}.
The direction of the inequality reflects the smaller capital required
to force a larger event.

\begin{proposition}[Corner criterion]\label{prop:corner}
The capped $\phi_K$ is admissible among deterministic symmetric
mergers if and only if $g(x)<g_K$ at every strict corner. It suffices
to check $x_i=t/i$ for $t<1$ arbitrarily close to one.
\end{proposition}
\begin{proof}
If a symmetric competitor $\phi'\le\phi_K$ is strictly smaller at
$p^0$, all $p_i^0$ are positive. Choose
$\phi'(p^0)<\alpha<\phi_K(p^0)\le1$, and put
\[
            \lambda=K\kappa_K/\alpha,\qquad
            x_i=1/(\lambda p^0_{(i)})<1/i .
\]
On $V/\lambda\in\sims$ the competitor rejects by domination. On the
added orthant the sorted clipped reciprocals are at most the sorted
$p^0$, so symmetry and monotonicity again imply rejection. If
$g(x)<g_K$, a permuted tree scaled by $\lambda$ and activated with
probability $\min(1,K/(\lambda g(x)))>\alpha$ contradicts validity
when $g(x)>0$. For an already attained target use activation one.
This argument uses no homogeneity or continuity of $\phi'$.

Every strict corner lies below a diagonal corner $(t/i)_i$ with
$0<t<1$, whose added orthant is smaller. Conversely, equality
$g((t/i)_i)=g_K$ gives a valid competitor
\[
 F(v)=\max\{T(v),\min_i i v_i^*/t\},\qquad
 \phi'(p)=1\wedge K\kappa_K/F(1/p).
\]
Indeed the unit event for $F$ is the enlarged event and the scaling
argument of Section~\ref{sec:game} bounds $F(V)$. Prepend a
deterministic vector of ones at a new time zero with trivial
initial information, delaying the original filtration by one
step. A stopping time either stops immediately or induces an
old stopping time. Joint validity is preserved and the maxima
become $1\vee V=1/p$ (\TGD, Section~F.6). Thus the same bound
applies to $F(1/p)$, also for Definition~3.1 by \TGD,
Lemma~4.2(b). The displayed competitor is Borel and monotone.
If any $p_i=0$, set $\phi'(p)=0$. At
$p_{(i)}=i/(Mt)$ for $M>K\kappa_K/t$ the two statistics are $M$
and $Mt$, respectively, with both caps inactive. Hence the
improvement is strict.
\end{proof}

\begin{proposition}[Partial region in every dimension]\label{prop:partial}
For each $K\ge2$, strict enlargement holds if
\[
 x_K<1/K,\qquad x_1<1/(K-1),\qquad x_i\le1/K\quad(2\le i<K).
\]
It also holds at every diagonal corner with $0<t<g_K$.
\end{proposition}
\begin{proof}
Choose a sole-rank-$K$ path with final label $j$ by
Proposition~\ref{prop:strict}. If another maximum reaches $1/(K-1)$,
lower the last leaf to $x_K e_j$. All previous grid records persist
by Lemma~\ref{lem:entry}, and the other records suffice.

Otherwise stop on the path at the first time $K-1$ labels have
reached $1/K$. The missing $j$ is below $1/K$. As next observation
use the first time $j$ reaches $1/K$ or an earlier label reaches
$1/(K-1)$. Entry is forced and no new grid record can intervene.
Some positive mass must reach the higher price without that arrival
of $j$, by its conditional mean. The selected path instead ends
at $e_j/K$ at this observation. Pair a small mass $\eta>0$ of that
leaf, reduced to $x_K e_j$, with a higher outcome of mass $p$ and
quote $z\ge1/(K-1)$, by first revealing their conditional mean.
Its higher coordinate is at least $pz/(p+\eta)\ge x_1$ for small
enough $\eta$. Keep the remaining mass and continuations unchanged.
Only $j$ decreases earlier, where it was below $1/K$. The paired
leaf now covers the corner at strictly reduced root cost.

For the diagonal use the ladder of \TGD, Proposition 5.6. Eliminate
labels in uniformly random order, keeping value $t/r$ on each
of $r$ survivors and zero elsewhere. The values are martingales
with sum $t$ and ordered maxima $t/i$. Thus $g(x)\le t<g_K$.
\end{proof}

\subsection{A strictly larger diagonal range}

\begin{proposition}\label{prop:diagonal}
For $K\ge2$ write $p=1-g_K/g_{K-1}$, with $g_1=1$, and $m=\lfloor K g_K\rfloor$.
Then $p>0,\ 1\le m<K$, and
\[
 g_K(t)<g_K\quad\text{if}\quad 0<t<
 \min\left\{\frac{m+1}{K},\,g_K+\frac{p}{m-p}
                          \left(g_K-\frac mK\right)\right\}.
                                                         \tag{R}\label{eq:range}
\]
This extends $t<g_K$ whenever $K g_K$ is nonintegral. Exceptional
dimensions cannot be consecutive.
\end{proposition}
\begin{proof}
Work with the optimal \emph{word} distribution before stopping
its conditional-mean tree at any earlier physical entry. In a game of size $k$,
choose an optimal distribution and rename labels in order of first appearance.
The resulting distribution is optimal since any rule against it can be simulated
online before renaming, with exactly the same payoff under the original law. Its
tree from Section~\ref{sec:game} has first coordinate at least $1/k$ at the root,
since the first edge is deterministic. Label $k$ occurs only at endings of rank
$k$.

Let $P_k$ here be the probability of a rank-$k$ word ending. For $k\ge2$, ignore
all $1/k$ crossings and run an optimal $(k-1)$-label rule, assigning labels by
arrival at $1/(k-1)$. At most $k-1$ labels can be needed, since that many such
arrivals already trigger. This rule earns at least $g_{k-1}$ on every word ending
at a smaller rank. Hence $P_k\ge1-g_k/g_{k-1}$. Set $P_1=1$.
Strict decrease from Proposition~\ref{prop:strict} gives $P_k>0$.

Dropping coordinate $k$ altogether from the renamed tree saves at least $P_k/k$.
At a rank-$k$ ending every other label has already crossed $1/k$. Scaling the
remaining coordinates by $k/(k-1)$ therefore forces Simes in dimension $k-1$,
also preserving all earlier-rank endings. Consequently
\[
 0<P_k\le k g_k-(k-1)g_{k-1}<1\qquad(k\ge2),
\]
where the upper bound follows from strict decrease and $g_{k-1}\le1$. In
particular $K g_K>1$ and consecutive values cannot both be integers.

The size-$K$ ladder proves the result for $t<g_K$. We use a
positive lower bound on the first bare purchase to go farther.
For the rest of \eqref{eq:range}, assume $g_K\le t$ and the indicated strict
upper bound. This requires $m<Kt<m+1$. Suppose $g_K(t)=g_K$, and use an optimal
enlarged rule. First take all labels up through $t/(m+1)<1/K$, in any fixed legal
order. No bare advance has occurred. Every weight so far is zero. Indeed, at each
such price $y$ on label $i$, assuming all earlier weights zero, play a bare
optimal tree permuted to give $i$ root value $c_i\ge1/K$. It still forces the
union with the existing records. If weight $w$ were spent, future expected
payment would be at most $g_K-wc_i$, by the remaining budgets on this tree. The
target forces $w(c_i-y)\le0$, proving the induction.

Now advance one label $i$ to $1/K$ with weight $w$. After this arrival the
renamed tree with the last label assigned to $i$ and then zeroed out suffices to
force bare entry. Its other coordinates cost at most $g_K-P_K/K$, since the
deleted label's only needed record is already supplied. Consequently
$g_K\le w/K+g_K-P_K/K$, so $w\ge P_K\ge p$. The size-$m$ ladder on any subset
containing $i$ also suffices. The other $K-m$ requirements are covered by the
preliminary records. The remaining budgets give
\[
 g_K\le w/K+t-wt/m\le t-p(t/m-1/K).
\]
This contradicts \eqref{eq:range}. The proof explains the exceptional tie. When
$K g_K=m$, the ladder price at $t=g_K$ coincides with $1/K$, and this inequality
leaves no positive margin.
\end{proof}

\subsection{The exact support criterion}\label{sec:live}

Write $g=g_K$ and $g_t=g_K(t)$. We return to the word distribution
of Section~\ref{sec:game}. The following construction uses only
minimizers for the original event.

Call a bare terminal word \emph{live} if some minimizing $P$ gives it positive
mass. A prefix is live if it extends to a live word. One can choose a minimizing
$P$ with exactly this support, by averaging one minimizer per live word and using
convexity of $C$. One can determine the live edges with bare linear programs
alone. Use nonnegative terminal masses summing to one, impose both lower bounds
from each maximum in the $Z$ recursion, and fix the root sum to $g$. For every
prefix maximize its mass on this face and keep it precisely when the maximum is
positive. The inequalities suffice since the minimal recursion gives the smallest
possible root sum for those masses. All coefficients are rational.

At a nonterminal bare word $h$ write $d_i=K+1$ for an unseen label, and $d_i=d$
when its last level is $1/d$. Its next price is $1/(d_i-1)$. A \emph{maximal
nonterminal word} has the denominators $2,3,\ldots,K,K+1$ in some order. Its
length is $K(K-1)/2$. It has precisely $r-1$ records at or above $1/r$ for each
$r$, so every next move triggers. These are exactly the longest nonterminal
words, since the $r$-th smallest denominator must be at least $r+1$.

The condition in Theorem~\ref{thm:finite} is the existence of a
maximal nonterminal word $h$ satisfying
\[
 \boxed{\quad
 \forall i\ \exists q_i\preceq h\quad
 \#_i(q_i)=\#_i(h)\quad\text{and}\quad q_i i\ \text{is live.}
 \quad} \tag{L}\label{eq:live}
\]
Here $q\preceq h$ means that $q$ is a prefix of $h$, $\#_i$ counts occurrences of
label $i$, and $q_i i$ denotes concatenation. Thus a live next step on $i$ must
be available at some point after its last occurrence in $h$. The prefix may be
$h$ itself. For the unseen label one may always take the empty prefix by
permutation symmetry. For the last letter of $h$, the only choice is $h$, so $h$
is itself live. In particular \eqref{eq:live} can be tested by walking the
support tree, flagging every available next label at a node and clearing the flag
of the label just advanced before flagging the new node's children.

\begin{proof}[Proof of the support equivalence in Theorem~\ref{thm:finite}]
By Proposition~\ref{prop:corner} we need to determine when
$g_t<g$ for $t$ arbitrarily close to one.

\paragraph{Geometry of the added levels.}

Put $\tau=(K-1)/K$ and take $t>\tau$. On each label the levels alternate, with
$t/r$ immediately before $1/r$. Call a label marked when its next bare level has
been approached at the corresponding lower level, and clear that mark when it
actually advances. Delete the lower-level letters to read the bare prefix. Prior
to bare entry, corner entry requires exactly a maximal nonterminal word with
\emph{all} labels marked. Indeed, at $t/r$ the count must be at least $r$, and
for $r<K$ those labels have already crossed $1/(r+1)$. Nonentry to the bare event
caps the latter count at $r$. Thus every such cap is attained, giving the stated
denominators. Then exactly one additional mark is needed at each rank. The
converse follows by counting. In particular the last step to corner entry is a
mark.

\paragraph{Sufficiency.}
Assume \eqref{eq:live}.

Fix the minimizer above charging every live word and its conditional-mean tree
$v$. Follow $h$ in the enlarged game, inserting the final mark of each $i$ at
$q_i$, before leaving that prefix. For each actual advance first insert the
required mark just before it. Order simultaneous instructions for final marks
arbitrarily. Every mark used this way points to a live child of the current bare
prefix, including the preliminary marks since $h$ is live. The path ends at the
corner.

Run an optimal enlarged rule, clipping payments to the unpaid target and
extending by zero after payment. Write $D=g_t-L\ge0$ for the deficit after total
payment $L$, and $b$ for remaining budgets. At a current bare prefix $q$ let
\[
 M=b\cdot v(q)-D.
\]
While nonterminal, $D\le b_j$ for every $j$, since that label alone can now climb
to one. Also $D\le b\cdot v(qi)$ for \emph{every} live child $qi$. To see this,
follow its conditional word distribution starting with the edge $i$, inserting
missing lower levels immediately before the corresponding actual advances and
skipping marks already made. Stop on any earlier enlarged trigger. The payments
are bounded in expectation by $b\cdot v(qi)$, because each inserted or actual
price is at most the corresponding node value and the weights are adapted to this
finite revealed path. The argument works also after a mark, with the updated
budgets. At termination $D=0$ gives the same nonnegative margins directly.
Consequently $M\ge0$ and the margin at any chosen live child is at most $M/\rho$,
with $\rho=P(qi)/P(q)>0$, by averaging.

For a mark at $ty$, where $y$ is the next actual price of $i$, put $u=v(qi)$, so
$u_i\ge y$. Spending $w$ reduces that child's margin by $w(u_i-ty)$. With
$\epsilon=1-t$ this proves
\[
 yw\le M/(\rho\epsilon),\qquad
 M'\le(1+1/(\rho\epsilon))M,\qquad D'\ge D-M/(\rho\epsilon).
 \tag{L1}\label{eq:mark}
\]
At an actual advance on the prescribed path, $M'\le M/\rho$. Moreover
\[
 D'\ \ge\ aD-M/\rho,\qquad
 a=1-y/u_i+(y/u_i)\sum_{j\ne i}u_j>0.                         \tag{L2}\label{eq:advance}
\]
Indeed $D+M/\rho\ge b\cdot u\ge u_i(D-D')/y+D\sum_{j\ne i}u_j$. If $a=0$, the
child vector is $y e_i$. No other label could then advance anywhere below it, by
nonnegativity. The child is nonterminal, so every word below it would have to
cross a strictly higher next price on $i$. This contradicts the conditional mean
$y$ at the child, by stopping at that next crossing.

There are many preliminary marks in this description. For a mark inserted
immediately before its actual advance, combine the two steps. The combined margin
at the child is still at most $M/\rho$, since both purchases cost at most $y$.
Inequality \eqref{eq:advance} still holds since their total weight is at least
$(D-D')/y$. Thus only the $K$ final marks cost factors $1/\epsilon$.

For explicit constants put $\Delta=g-g_t$. Initially $M=\Delta,D=g_t$. Maintain
$M\le B\Delta/\epsilon^s,\ D\ge A g_t-C\Delta/\epsilon^s$ after $s$ final marks,
starting at $(B,A,C)=(1,1,0)$. At a final mark replace the triple by
$((1+1/\rho)B,A,C+B/\rho)$. At a combined advance replace it by
$(B/\rho,aA,aC+B/\rho)$. Equations \eqref{eq:mark}--\eqref{eq:advance} prove
these updates. At the end $D=0$, so
\[
 \Delta\ge\frac{A g\epsilon^K}{C+A\epsilon^K}
 \ge \frac{A g}{A+C}\epsilon^K>0.
\]
Here $A>0$ and $C$ are independent of $t$. For $0<t\le\tau$,
$g-g_t\ge g-g_{(1+\tau)/2}>0$, so decreasing the constant
if necessary gives the claimed bound throughout $(0,1)$.

\paragraph{Necessity and the plateau rule.}

There exists an optimal bare rule paying strictly above $g$ on \emph{every}
nonlive terminal word. The function $C(P)$ is a maximum of finitely many linear
functions by the recursion. The polytope of distributions with $C(P)\le z\le K$
is compact and contains $(P,C(P))$ for every distribution, since total payment
never exceeds $K$. Write $N(P)$ for the mass on nonlive words. At every vertex
with $z=g$, $N(P)=0$. Therefore for some $\delta>0$, $z-\delta N(P)\ge g$ at
every vertex and hence throughout. One can take the minimum of $1$ and the
positive ratios $(z-g)/N(P)$ at vertices with $N(P)>0$. The same separation
argument as in Section~\ref{sec:game}, subtracting $\delta$ from each nonlive
terminal payoff, gives a rule paying at least $g+\delta$ on every such word and
at least $g$ elsewhere.

Suppose \eqref{eq:live} fails. Ignore marks and follow this rule on actual
advances up to the first mark on $i$ at a bare prefix $q$ for which $qi$ is not
live. Such a mark must occur on every corner-first path, since its final marks
would otherwise certify \eqref{eq:live}. At this first exceptional mark simulate
the bare advance $i$ immediately, paying the rule's weight at $ty$. In the future
skip the corresponding actual advance if it occurs, simulate all other actual
advances, and ignore further marks except as follows. If the enlarged corner
triggers while the simulation is still nonterminal, simulate one triggering bare
advance at the price of that final mark. This is possible because the real bare
prefix is then maximal, and the simulated record vector dominates it. If the
simulation is strictly ahead in one coordinate it must already have triggered. If
the exceptional mark itself completes the corner its simulated advance already
triggers. Stop spending at simulated termination.

The simulated word always ends by enlarged termination. Every simulated move uses
the right label and weight, and at most two purchases lose at most $1-t$ each. On
a path with an exceptional mark the simulated word extends $qi$, hence earns at
least $g+\delta$ before losses. Other terminating paths end by ordinary bare
entry. The constructed rule guarantees $g$ for
\[
             \max(\tau,1-\delta/2)<t<1.
\]
Since $g_t\le g$, this is an interval of equality. The explicit
improvement is $1\wedge K\kappa_K/F(1/p)$ with $F$ as in
Proposition~\ref{prop:corner}. The simulation uses only observed
prefixes, so it defines a deterministic rule.
\end{proof}

\subsection{A flat left derivative}\label{sec:derivative}

\begin{proposition}\label{prop:derivative}
For every $K\ge2$,
\[
                 0\le g-g_t=O_K((1-t)^2)\quad(t\uparrow1).
\]
In particular the left derivative at one, defining $g_K(1)=g_K$, is zero even in
the admissible cases.
\end{proposition}
\begin{proof}

Use a \emph{duplicate-price word game}. Keep exactly the letters and stopping
convention for $t>\tau$, including the distinction between the mark and the
actual advance, but pay $1/r$ at both copies. This auxiliary game has value $g$.
Simulating any duplicate rule against bare words by inserting paired letters
immediately gives the upper bound. For the lower bound, run a bare rule using
just the marks as the advances. On any terminating word these marks force the
bare event, since every actual advance was preceded by its mark, and at a corner
the marks alone reach all ranks.

No optimal distribution in this duplicate game charges a corner-first ending. To
prove it use its tree from Section~\ref{sec:game}, and play a bare optimal rule
on marks alone, clipped at $g$. Let $W$ be the total nominal payment and $Y$ the
vector at a leaf. Write $v_i$ for the arriving label's node value at each
purchase and $y$ for its nominal price. The three nonnegative quantities
\[
 W-g,\qquad \sum w(v_i-y),\qquad b^{\rm end}\cdot Y
\]
have expectations summing to zero, by conditioning $Y$ at the purchase nodes and
using the root sum $g$. Thus they vanish on all positive-mass paths. At every
prefix the unpaid amount equals the dot product of remaining budgets with the
node vector, by conditioning the remaining payments and unspent terminal value.

At the first purchase clearing the target, all budgets just before it are
positive. Indeed the mark-only bare rule with positive deficit must still cover a
climb by any one label alone. The purchase has positive weight, so its label $i$
is at exactly its price $y$. Just after payment the dot product is zero. Thus
this node has vector $y e_i$. No other label can make any further move below it.
The purchase must be the first triggering mark in the mark-only simulation.
Otherwise every descendant path must still reach a strictly higher mark on $i$ to
end, contradicting its conditional mean. This uses that every terminal word has a
triggering mark-only prefix.

On a corner-first word this triggering mark is strictly earlier than the final
mark. Immediately before the final mark the actual profile is maximal and at
least one other final mark is present since $K\ge2$. That other mark together
with the actual records already triggers the mark-only simulation. From the node
$y e_i$ just identified, the only possible next step is therefore the actual copy
of $y$ on $i$. It cannot trigger the bare event on the assumed corner-first word.
An actual copy cannot newly complete the corner either. The same holds on every
descendant, since this step and its prefix are fixed. Hence all descendants must
reach a strictly higher mark on $i$, again impossible by conditional expectation.
This proves the assertion.

Apply the vertex argument of Section~\ref{sec:live} to this duplicate game. There
is a rule with payment at least $g$ everywhere and at least $g+\delta$ on
corner-first words, for some $\delta>0$. Use the same weights at the true prices.
It loses at most $K\epsilon$ on any word, where $\epsilon=1-t$, by the budgets. A
second rule ignores marks except when a mark finishes the corner. Then it takes
the corresponding triggering bare step, losing at most $\epsilon$ there. It
guarantees $g$ on bare-first words and $g-\epsilon$ on corner-first words. For
sufficiently small $\epsilon$, take the pointwise convex combination of these
weight tables giving the first rule fraction $\epsilon/\delta$. It pays at least
$g-K\epsilon^2/\delta$ everywhere. Indeed on a corner ending the extra slack
contributes $\epsilon$,
covering the loss of the second rule. Convex combination preserves
the individual budgets and gives a deterministic table.
\end{proof}

\begin{corollary}
The only possibilities near one are an interval of equality or
\[
       g-g_t\sim c(1-t)^j,\qquad c>0,\qquad j\in\{2,\ldots,K\}.
\]
\end{corollary}
\begin{proof}
The enlarged words and terminal rows are fixed for $t>\tau$. Include a value
variable in $[0,K]$ in the finite rule polytope and bound it above by each
terminal payment. The coefficients are affine in $t$. Each candidate vertex
obtained from a full-rank selection of active constraints is rational in $t$ by
Cramer's rule. There are finitely many selections. The signs of their nonzero
determinants, feasibility tests and pairwise value differences are fixed
sufficiently close to one from the left, after clearing denominators. A
maximizing vertex exists by compactness, so the optimum there is one rational
function. Its bounded difference from $g$ has a removable singularity if
necessary. If \eqref{eq:live} holds, Proposition~\ref{prop:derivative} and the
quantitative bound of
Section~\ref{sec:live} give the asserted range for its vanishing order. Otherwise
the plateau rule gives equality.
\end{proof}

\section{Exact corrections and admissibility through seven}\label{sec:numerics}

We complete the proof of Theorem~\ref{thm:finite}. The corrections
at two and three are due to \TGD, Theorem~1.1(c), and the value at
four to He \cite{he}. At two, symmetric admissibility is
\TGD, Proposition~F.5(c). Table~\ref{tab:live} gives a single
support witness at each size. The exact seven-label value, in
units of the guarantee, is
\begin{equation}\label{eq:seven}
 g_7=\frac{83208136158551896258199691434094236763426686805233122138761291109}
 {150219648354324849279377956331165761524259947243539865493175432100}.
\end{equation}
The sharp correction is its reciprocal.

\begin{table}[tb]
\centering
\caption{Sharp corrections and witnesses for \eqref{eq:live}.
The entries in the last column are the lengths of the prefixes
$q_i$ in label order, with labels numbered from one.}
\label{tab:live}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rcll@{}}
\toprule
$K$ & $\kappa_K$ & Maximal word $h$ & Prefix lengths\\
\midrule
2 & $4/3$ & \texttt{1} & 1, 1\\
3 & $3/2$ & \texttt{112} & 2, 3, 3\\
4 & $1920/1193$ & \texttt{111223} & 3, 5, 6, 6\\
5 & $79293900000/46996167149$ & \texttt{1111222334} & 4, 7, 9, 10, 10\\
6 & $73277119707822000/41811696974956223$ & \texttt{123333311122445} & 10, 12, 7, 14, 15, 15\\
7 & $1/g_7$ & \texttt{121233333322211444556} & 15, 13, 10, 18, 20, 21, 21\\
\bottomrule
\end{tabular*}
\end{table}

\subsection{Matching witnesses and live edges}

At seven, for example, mark label 3 at length 10, label 2 at 13
and label 1 at 15. The other marks come at lengths 18, 20 and twice
at 21. Each is a live next edge. The following finite verification
gives both inequalities for the price and establishes liveness
without solving any enlarged game.

Represent an unseen label by $m_i=K+1$ and a seen one by its last
denominator. Use common integer units for the deficit $D>0$ and
the budgets $b$. A move on $i$ has $r=m_i-1$. If $b_i\ge rD$,
finish immediately. Otherwise put $d=rD-b_i>0$ and retain $u$
on that label. The child target is $(d+u)/r$ and the constraint
\eqref{eq:cuts} for a child root $v/n$ reads
\[
 (rv_i-n)u\ge nd-r\sum_{j\ne i}b_jv_j .
\]
In particular let $a\le r$ be the largest rank with exactly $a-1$ records already
at $1/a$ or higher. Climbing this label alone triggers at $1/a$. If $b_i<aD$, its
axis tree suffices to disprove the request. Otherwise $a<r$ in this case, and the
cut from $e_i/a$ gives $u\ge da/(r-a)$.

Try the strongest stored lower bound on $u$ against the child. An unsuccessful
visit supplies another cut. A violated zero-slope cut itself realizes the
crossing. A lower bound exceeding $b_i$ also gives a cheaper tree, by evaluating
its cut at $b_i$. When opposed bounds conflict, mix their two child trees so the
mean of label $i$ equals $1/r$. If the bounds are from $x/n$ and $y/m$ with
$rx_i>n,\ ry_i<m$, use masses proportional to $n(m-ry_i)$ and $m(rx_i-n)$. The
positive combination cancels the slope of the incompatible inequalities, so the
weighted cost is strictly below the request. The crossing at the new parent
supplies the needed record before either continuation. These operations explain
the search and the stored binary trees.

\paragraph{Checking the rule.}
The lower bound on $g_K$ uses only successful decisions in the final exact pass.
At each continuing move the verifier checks nonentry and $0<u\le b_i$. For
$u=L/H$ it passes budgets $rHb_j$ for $j\ne i$, $rL$ on $i$, and target $Hd+L$,
dividing all by a common divisor. This is exactly the child game after spending
$b_i-u$. The recursion certifies every possible next letter up to permutation of
equal (record, budget) pairs. Sorting again after each move preserves the
choices, since the permutation can be tracked from the observed history. The
recursion has strictly increasing total numbers of crossings. A successful return
from the root therefore certifies a rule by induction. The search terminates
because, inductively, each position has a finite set of possible returned costs.
These come from axis costs, relabeled child costs and pairwise mixtures at the
crossing price. Every new failed child query strictly violates the current
candidate and cannot repeat an already enforced cut. The root trials that fail
decrease strictly among finitely many values.

For exact reuse at fixed records one can cap each budget at $(m_i-1)D$. If a
capped label ever arrives it can then clear the initial target by itself, and
until then its budget is untouched. Thus a coordinatewise larger vector of capped
budgets divided by target can reuse a proved rule by scaling. Only exact
cross-products are used in this comparison. In separate preliminary passes,
integer buckets of normalized budgets are used to find trial cuts cheaply. Their
apparent successes are discarded, and the exact cache starts empty. The trial
targets and these buckets only affect the search order. Even arbitrary proposed
cuts would suffice for the proof if the exact recursion succeeds and the
independently checked forcing tree matches its value.

\paragraph{Checking the tree.}
For the upper bound on $g_K$ the program reconstructs every conditional mean from
positive split probabilities and axis leaves, including the permutations. It
checks the sum at the root and walks both children with running grid records
until bare entry, breaking ties in label order. Any leaf without entry fails the
check. The distribution of the resulting words is optimal, since any bare rule
played on these observed crossings has expected payment at most the tree cost, by
Section~\ref{sec:game}. Thus every encountered edge is live. One such
distribution suffices to prove \eqref{eq:live}. Failure to see the edges in a
single distribution would not settle necessity. The three additional feasibility
checks in Section~\ref{sec:stair} use the same exact recursion. All tree means,
budget comparisons and values in the program use integers or fractions.

For reproducibility the initial targets at $K=2,\ldots,7$ are
$1,1,0.63,0.60,0.570597,0.565$, respectively. At the resulting
matching values, the check for each displayed word verifies
its length and multiplicities, that $i$ does not occur after
position $|q_i|$, and that the prefix $q_i i$ actually occurs
in the tree. This proves the finite assertions by \eqref{eq:live}.

\subsection{The canonical staircase fails at six}\label{sec:stair}

Write $g=g_K$. Let $h_0=1^{K-1}2^{K-2}\cdots(K-1)^1$, with exponents denoting
repetitions, and let $L(h_0)$ be the payment of an optimal bare rule there. Then
\[
  g-L(h_0)=1/K\text{ for every optimal rule}
       \quad\Longleftrightarrow\quad h_0 K\text{ is live}.
\]
The unused label can pay at most $1/K$ on the last step. A live terminal word
must pay exactly $g$ under every optimal rule by averaging against an optimizer
charging it. This alone would allow a smaller deficit and a smaller final
purchase. However increasing just that terminal purchase to one preserves
optimality, so the deficit must be $1/K$. Conversely, on a nonlive terminal word
the strict-slack rule of Section~\ref{sec:live} pays more than $g$, forcing a
smaller deficit. This also explains why checking one chosen optimal rule does not
decide the identity.

For $2\le K\le5$ the canonical terminal edge occurs in the checked
support, proving the universal identity in those dimensions.

\paragraph{An optimal rule with a smaller deficit.}
For $K=6$ put
\[
 b_6=\frac{15610741272964}{20354755474395},\qquad
 D_6=g-(1-b_6)/6.
\]
After the first $1/6$ arrival keep $b_6$ of its budget. The verifier proves
feasibility with deficit $D_6$ and all other budgets one. If the same label next
reaches $1/5$, the verifier proves feasibility for both choices
\[
 b_5\in\{69/100,7/10\},\qquad D_5=D_6-(b_6-b_5)/5
\]
with the same other budgets. For a different next letter use the certified rule
from the first state. On a repeat keep $7/10$. Unless that same label next
reaches $1/4$, use its certified $7/10$ continuation. On a third consecutive
appearance, use the $69/100$ rule with an extra $1/100$ spent at $1/4$, and then
its unchanged continuation. Budgets now coincide with the latter rule's budgets.
On every extension of this triple the payment increases relative to that rule by
\[
              \frac1{100}\left(\frac14-\frac15\right)=\frac1{2000}.
\]
The modification is defined by observed prefixes, and works after any relabeling.
The first-state certificate and the two second-state certificates cover every
alternative. On $h_0=1^5 2^4 3^3 4^2 5^1$ the last unused label could
supply at most $1/6$ on the next step under the $69/100$ rule.
Thus the modified deficit is at most
\[
 \frac16-\frac1{2000}=\frac{997}{6000}<\frac16 .
\] Clipping at the target, if desired, preserves this bound. The six-label
canonical terminal word is absent from \emph{every} optimum, even though another
order satisfies \eqref{eq:live}.

\subsection{Sibling values and ordered splits}

Consider a positive-probability path to a sole-rank-$K$ leaf $e_j/K$
in a binary optimal tree. At a split on the path, the other child
is its sibling. Take the coordinatewise maximum of the \emph{root
vectors} of the siblings, delete coordinate $j$ and sort the remaining
coordinates in decreasing order as $u_1,\ldots,u_{K-1}$.

\begin{proposition}[Unordered sibling criterion]\label{prop:sibling}
If
\[
                         u_i\ge1/i\quad(1\le i<K),
 \tag{S}\label{eq:S}
\]
then $g(x)<g_K$ at every strict corner. Any subset of the splits
satisfying \eqref{eq:S} suffices.
\end{proposition}
\begin{proof}
Fix $0<t<1$ with $t\ge\max_i i x_i$. Replace the final leaf by
$x_K e_j$. Work upwards in the unfolded tree. At a selected split
let $A$ be the sibling of probability $p$, $B$ the original
continuation and $B'$ its modified copy, using the same letters
for their roots. Set $q=\min(1,p/t)>p$. With probability $1-q$
follow an untouched $B$. With probability $q$ first reveal
\[
             R=(p/q)A+(1-p/q)B',
\]
then resolve this mixture. Omit any zero-probability branch.
The new parent is
\[
        (1-q)B+qR=pA+(1-p)B-(q-p)(B-B').
\]
By induction the old parent loses only a nonnegative amount in
coordinate $j$. At an unselected split retain the probabilities
and recompute the mean, multiplying the decrease by $1-p$.

On any departure from the modified path all old Simes-relevant records
are preserved because every decreased value on the shared prefix was
below $1/K$. On the fully modified path each $R$ dominates $tA$.
Taking maxima coordinate by coordinate before sorting, \eqref{eq:S}
covers the first $K-1$ targets and the final leaf supplies $x_K$.
The root saving is $1/K-x_K$ multiplied by $q-p$ at each selected
split and by $1-p$ at every other split. All factors are positive.
\end{proof}

\begin{corollary}[Ordered spine formula]\label{cor:spine}
After relabeling, suppose $j=K$ and the path has designated splits
in order $i=1,\ldots,K-1$, possibly separated by other nodes. At
split $i$ the current value of label $i$ is $h_i=1/(i+1)$, its
sibling is the leaf $e_i/i$, and the continuation has value zero
in that coordinate. If the full path has probability $\pi$, an
attainable saving is
\[
 \Delta(x)=\pi(1/K-x_K)\prod_{i<K}\frac{q_i-p_i}{1-p_i},
 \qquad p_i=\frac{i}{i+1},\qquad q_i=\frac{h_i}{\max(h_i,x_i)} .
 \tag{O}\label{eq:spine}
\]
\end{corollary}
\begin{proof}
The conditional mean forces sibling probability $p_i$. Use
$q_i>p_i$ in the preceding construction. Since only the last label
can decrease, $R_i$ has coordinate $i$ equal to
$p_i/(i q_i)=\max(h_i,x_i)$. Each designated sibling still triggers
using the preceding $i-1$ marks. The factors replace the continuation
probabilities $1-p_i$ in $\pi$ by $q_i-p_i$.
\end{proof}

\begin{proposition}[Extracting splits from records]\label{prop:marks}
Suppose on a sole-rank-$K$ path with last label $j$ the other labels
can be ordered $j_1,\ldots,j_{K-1}$ so that the first hits of
$1/(r+1)$ by $j_r$ occur in nondecreasing time order. Then
$g(x)<g_K$ for every strict corner.
\end{proposition}
\begin{proof}
Mark these nodes. At mark $r$ the preceding $r-1$ records are at
least $1/r$, and the current value of $j_r$ lies in
$[1/(r+1),1/r)$ since the path has not triggered. Some descendant
leaf pays on $j_r$ by conditional expectation. Every such leaf is
$e_{j_r}/r$. Indeed all lower levels of $j_r$ have been recorded,
its next level $1/r$ triggers immediately, and
Lemma~\ref{lem:entry} rules out any overshoot at payment.

Divert a sufficiently small amount $\eta>0$ of the mass of one such
leaf, strictly less than its mass, to a new immediate terminal sibling
at the mark. The other child is a copy of the marked subtree with
that mass removed. In common mass units an affected node there of
old mass $m$ and vector $v$ now has vector
\[
                       (mv-\eta e_{j_r}/r)/(m-\eta).
\]
The marked parent keeps its value. Only $j_r$ can decrease in the
copy. Its lower levels were already recorded, and a later necessary
crossing at $1/r$ is terminal and retains its value. The new immediate
sibling triggers by the earlier marks.

Make the diversions in order, successively in the residual copy for
coincident marks. The later paying leaves have distinct labels, so
they retain positive mass and their marked coordinates cannot
decrease. By finiteness and continuity, the diversions can preserve
every strict grid gap along the chosen path. In particular $j$ stays
below $1/K$ before the leaf. The new binary splits provide precisely
the siblings required by \eqref{eq:S}. At any intervening split,
including a nonbinary one, propagate the change by the original
continuation probability. Proposition~\ref{prop:sibling} now applies.
\end{proof}

\begin{remark}\label{rem:flat}
A last-rank leaf need not itself satisfy \eqref{eq:S}. In the
three-dimensional optimum below the right-right path visits
\[
 (1/3,2/9,1/9),\qquad (0,1/3,2/9),\qquad e_3/3 .
\]
The maxima are flat at $1/3$. The sibling roots are
$(1/2,1/6,1/18)$ and $(0,1/2,1/6)$, giving only $(1/2,1/2)$ after
deleting label 3. Condition \eqref{eq:live} instead asks about edges in the union
of optimal word supports.
\end{remark}

\subsection{Independent branch certificates through six}

The following verification also gives explicit gains at every
corner in dimensions two through six. It uses the original
label order in the search and renames fresh labels by first
appearance. Its trees need not be the ones used in
Table~\ref{tab:live}.

\paragraph{Generating the two witnesses.}
Represent an unseen label by denominator $K+1$, and advance $r+1$
to $r$ at price $1/r$. At a proposed deficit $G$, use common integer
units for $G$ and the budgets. For each possible next letter use
\eqref{eq:cuts}. With $c=v/n$ the constraint reads
\[
 (rv_i-n)u\ge n(rG-b_i)-r\sum_{j\ne i}v_j b_j .
\]
Start with the singleton lower bound and $u\le b_i$. Try the least
allowed $u$ and ask the child for the remaining guarantee
$G-(b_i-u)/r$. A cheaper child tree gives a violated constraint.
Keep these constraints for that labeled record state. Inconsistent
bounds give a cheaper parent by the mixture in Section~\ref{sec:game}.
Each failed trial removes a candidate using a cut from a finite list.
On failure at the root replace the target by the new tree's root sum.
The sums decrease strictly until a feasible rule is found.
Only the final matching witnesses are needed for the proof.
The verifier replays the elementary certificates of
Section~\ref{sec:practical} directly.

\begin{table}[tb]
\centering
\caption{Matching certificates. Words end at first entry. Canonical
words name labels in order of first appearance. The last two columns
count leaves with sole rank $K$ and those satisfying \eqref{eq:S},
respectively.}\label{tab:cert}
\small
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$K$ & Canonical words & Labeled words & Leaves & Sole $K$ & Sibling covers\\
\midrule
2 & 2 & 4 & 2 & 1 & 1\\
3 & 11 & 63 & 6 & 3 & 2\\
4 & 322 & 7\,420 & 25 & 10 & 3\\
5 & 88\,417 & 10\,303\,925 & 147 & 59 & 12\\
6 & 327\,649\,597 & 230\,829\,184\,056 & 922 & 396 & 8\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Verifying the guarantee.}
Each listed arrival specifies the next row and either the absolute
weight (through five) or the fraction of the budget retained (six).
A missing entry spends all of that label's
budget and ends spending. Visit every previously seen label and one
fresh representative at each unpaid prefix, keeping individual budgets.
For listed entries check feasibility and absence of entry before
recursing. For each missing entry check that this last purchase pays
the entire deficit. Only then count the suffixes by a shared recursion
with zero spending. This proves coverage of all words by relabeling.

As a check on completeness, sort the letter counts before entry as
$a_0\le\cdots\le a_{K-1}$. Safety means exactly $a_j\le j$. Every
ordering leading to a safe vector stays safe. If $m_t$ labels have
count $t$ and $D=\sum_j a_j$, then the number of labeled words
from this profile with the last move from count $t$ is
\[
 \frac{K!}{\prod_s m_s!}\frac{D!}{\prod_j a_j!}\,m_t
 \quad\text{when }\#\{j:a_j>t\}=K-t-1 ,
\]
and zero otherwise. The count after appending the letter uses
$d=K-m_0+\ind_{\{t=0\}}$ distinct labels. Summing agrees for each
$d$ with the canonical counts multiplied by $K!/(K-d)!$
(Table~\ref{tab:cert}). On the word advancing labels
$i=1,\ldots,K-1$ in turn to $1/(i+1)$ the verified deficit is
\emph{exactly} $1/K$ for each of these particular rules. The counterexample in
Section~\ref{sec:stair} explains why this check alone cannot
establish a universal identity.

\paragraph{Verifying the tree.}
A leaf stores a label and its terminal payment. Each internal node
stores a rational left probability and its two children. Recompute
vectors by conditional means and carry forward separate running
maxima along every unfolded path. The program checks the root sum,
first entry on every leaf and the equalities of
Lemma~\ref{lem:tight} at each prefix. Root sum and guarantee coincide
at the reciprocals of the displayed values for five and six. For
two, three and four the same checks recover $4/3,3/2$ of \TGD\ and
$1920/1193$ of He \cite{he} as corrections.

\begin{table}[tb]
\centering
\caption{One ordered spine per tree. L and R select the left and right
child. The root has depth zero. The last column is the largest value
of the final label strictly before the leaf.}\label{tab:paths}
\small
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}rlcrr@{}}
\toprule
$K$ & Path & Split depths & Path probability $\pi$ & Prior maximum\\
\midrule
2 & \texttt{R} & 0 & $1/2$ & $1/4$\\
3 & \texttt{LRR} & 1,2 & $1/9$ & $1/9$\\
4 & \texttt{LLRLRR} & 2,4,5 & $9/800$ & $1/16$\\
5 & \texttt{LLLRLLRLRR} & 3,6,8,9 & $2612271/5286260000$ & $1/25$\\
6 & \texttt{LRLLRLLRRLRR} & 4,7,8,10,11 & $129631/13410335268$ & $24952583/439020000$\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Splicing and lifting.}
Table~\ref{tab:paths} gives the designated splits in the generated
trees. The label order, including the final label, is $1,\ldots,K$
through five and $3,1,2,4,5,6$ at six. At each designated split
the verified triple of values on its label is
$(1/(i+1),1/i,0)$ at parent, terminal sibling and continuation.
The program rebuilds the ordered splices at $x_i=t/i$ for
$t=0,7/10,999/1000$, and all sibling covers of Table~\ref{tab:cert}
at the last value. At six and $t=999/1000$ the ordered saving is
\[
              \frac{\pi\,5!}{6000\cdot999^5}
              =\frac{129631}{667170878048818279300236600}.
\]
For \emph{every} strict corner, positivity follows from
\eqref{eq:spine}. Proposition~\ref{prop:corner} proves admissibility.

At six the first two root values are $1/6$ and the total probability
of sole rank six is $1528466788461839/12212853284637000$.
Lowering all 396 such leaves and applying the mixture of
Proposition~\ref{prop:strict} with $p=6/7$ gives root cost
$g_6-P_6/(6\cdot7^2)$. Both branches are checked on every path.
This illustrates the strict dimension step. The separate matching
certificates give the sharper value in \eqref{eq:seven}.

\section{A randomized merger and simultaneous inference}\label{sec:random}

Ramdas and Manole \cite{rm} develop randomized improvements of
probability inequalities. Xu and Ramdas \cite{xr} use a common
uniform variable to randomize multiple tests under dependence.
Section~F.5 of \TGD\ discusses randomization of potential tests.
For corrected Simes we derive an explicit lower bound on the
collection at a nonrejecting prefix, even when the optimal rule
uses its full history.

\begin{theorem}[Randomized domination]\label{thm:random}
Let $K\ge2$, let $U$ be uniform on $(0,1)$ independently of the
entire input experiment, and put $\delta_K=1-\kappa_K/K$. Then
\[
 \phi_{R,K}(p,U)=
 \begin{cases}
 \min\{\phi_K(p),\,\kappa_K p_{(K-1)}\},& U\le\delta_K,\\
 \phi_K(p),& U>\delta_K
 \end{cases}
\]
is a valid randomized merger at every level $0<\alpha<1$. It is
symmetric and nondecreasing in the inputs for each seed. It is
everywhere at most $\phi_K$ and strictly smaller with positive
probability on attainable inputs. Its worst-case rejection probability
at each level is $\alpha$.
\end{theorem}

\begin{proof}
Write $\kappa=\kappa_K$. Since $1\le\kappa\le H_K<K$,
$0<\delta_K<1$. First work on the finite grid of prices $\lambda/r$.
Scale the optimal unit rule to collect at least one on success,
with weight budget $\kappa/\lambda$ per label. At an unsuccessful
prefix with at least $K-1$ arrivals at the lowest price there is
exactly one missing label. Its next letter at $\lambda/K$ completes
the event, adding at most $\kappa/K$ to the collection. The rule
must therefore already have collected at least $\delta_K$ on
\emph{every} such prefix. Thus it covers the increasing grid payoff
\[
 J_\lambda(v)=\ind_{\{T(v)\ge\lambda\}}
   +\delta_K\ind_{\{T(v)<\lambda,\ v_{K-1}^*\ge\lambda/K\}} .
\]
To pass to actual suprema, run this argument at
$(1-\epsilon)\lambda$ with budgets $\kappa/((1-\epsilon)\lambda)$.
The serialized arrivals cover at least $J_\lambda(V)$, including when
a supremum equals an unattained threshold. The stopping-weight bound
gives $\E J_\lambda(V)\le K\kappa/((1-\epsilon)\lambda)$. Let
$\epsilon\downarrow0$.

At $\lambda=K\kappa/\alpha$ all tested prices exceed one. Thus
$J_\lambda(V)$ is exactly the conditional rejection probability
over $U$, proving validity. The conclusion also holds for the
jointly valid $p$-vectors of \TGD, Definition 3.1. For each $\eta>0$
that definition gives a copy $p'$ and process reciprocals
$\widehat p\le p'+\eta\ind$ almost surely. Use an independent seed
on this space. Both sections have Lipschitz constant at most
$K\kappa$ in the supremum norm. Rejection at $p'$ implies rejection
at $\widehat p$ at level $\alpha+K\kappa\eta$. Let $\eta\downarrow0$.

For strictness take $K-1$ entries equal to $t\in(0,1/\kappa)$ and
one equal to one. Then $\kappa t<\min(1,K\kappa t/(K-1))=\phi_K(p)$.
A common pulse of height $1/t$ on those labels with probability $t$,
zero otherwise, realizes the point. Finally the randomized rejection
region contains the precise deterministic one for every seed.
\end{proof}

Validity here averages over the independent seed. At $K=2$ the
improved section alone rejects when $\min p_i\le3\alpha/4$.
Independent pulses hitting this threshold with probability
$3\alpha/4$ each give rejection probability
$1-(1-3\alpha/4)^2>\alpha$ for $0<\alpha<8/9$.

\subsection{One seed for all intersections and all looks}

Consider a fixed family $[K]=\{1,\ldots,K\}$ with true set $I_0$.
Assume each true stream is valid in the filtration of the whole
experiment. At every look $n$ and for every nonempty intersection
$I$ of size $s$ use $\phi_{R,s}(p(I;n),U)$ with the \emph{same}
independent $U$, taking the singleton rule to be the identity.
For fixed $U$ rejection is nested in the level and persists over
time. We use the true-discovery formulation of closed testing
\cite{gs,ghs}. For closure with growing families see de Heide \cite{dh}.

\begin{corollary}\label{cor:closure}
At fixed level $\alpha$ let $\mathcal U_n$ consist of the empty set
and the intersections not locally rejected by time $n$. Then with
probability at least $1-\alpha$, simultaneously for all $n$ and
$R\subseteq[K]$,
\[
 d_n(R):=|R|-\max_{I\in\mathcal U_n}|I\cap R|
                   \le |R\setminus I_0|.
\]
These lower bounds dominate those based on $\phi_s$ pathwise,
and strict improvement is possible.
\end{corollary}
\begin{proof}
If $|I_0|\ge2$, apply Theorem~\ref{thm:random} to its suprema.
For $|I_0|=1$ use the ordinary maximal bound
$\Prob\{\sup_n E_n^i\ge1/\alpha\}\le\alpha$.
In either case $I_0$ remains in every $\mathcal U_n$ with
probability at least $1-\alpha$. The empty set always remains. On this event
the maximum is at least $|I_0\cap R|$ for every $n,R$. The randomized
test only removes sets. For the full family of size $s\ge2$, take
$s-1$ entries equal to $\alpha/\kappa_s$ and the last equal to one.
The full intersection survives the deterministic test but is removed
when $U\le\delta_s$. Thus $d_n([s])$ rises from zero to at least one.
The pulse in Theorem~\ref{thm:random} realizes this configuration.
\end{proof}

For fixed $s$ and $j=|I\cap R|$ it suffices to test the $j$ largest
running $p$-values in $R$ together with the $s-j$ largest outside.
Their sorted vector dominates every other feasible choice, so some
such $I$ survives exactly when this one does. Maximize $j$ over the
surviving choices. This uses only symmetry and monotonicity.

\begin{table}[tb]
\centering
\caption{Local denominators and randomization probabilities. The
ordinary threshold at rank $r$ is $r\alpha/(s\kappa_s)$. When
$U\le\delta_s$ the extra threshold at rank $s-1$ is
$\alpha/\kappa_s$ for $s\ge2$.}\label{tab:local}
\small
\begin{tabular}{@{}rcc@{}}
\toprule
$s$ & $s\kappa_s$ & $\delta_s$\\
\midrule
1 & $1$ & $0$\\
2 & $8/3$ & $1/3$\\
3 & $9/2$ & $1/2$\\
4 & $7680/1193$ & $713/1193$\\
5 & $396469500000/46996167149$ & $31137387149/46996167149$\\
6 & $439662718246932000/41811696974956223$ & $29598843690319223/41811696974956223$\\
7 & $7/g_7$ & $1-1/(7g_7)$\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Thresholds for FDP exceedance}

Table~\ref{tab:local} gives the local constants. The same corrections
enter a separate bound for self-consistent testing (\TGD,
Theorem 7.2). Suppose $K_0=|I_0|\ge1$, $0<q<1$, and for every $n$
all $i\in R_n$ satisfy $p_i(n)\le q|R_n|/K$. Put
the false discovery proportion $\FDP(R)=|R\cap I_0|/(1\vee |R|)$. For $0<x\le1$ and
$m_x=\min(K_0,\lceil xK\rceil)$,
\[
 \Prob\{\exists n:\FDP(R_n)\ge x\}\le
              \min\left(1,\frac{q K_0}{xK}\kappa_{m_x}\right).
\]
Indeed the event requires $i=\lceil x|R_n|\rceil\le m_x$ true
records of at least $K/(q|R_n|)$ at some nonempty $R_n$.
Thus the statistic restricted to the first $m_x$ true ranks reaches
$xK/q$. Apply \TGD, Proposition 5.12. For unknown $K_0$ we may take
$q=x\alpha/\kappa_{\lceil xK\rceil}$, and for known $K_0$ we may take
$q=x\alpha K/(K_0\kappa_{m_x})$ when below one. For $K=100$ and
$\alpha=1/20$ the unknown-count choices at $x=0.04$ and $0.05$ are
$1193/960000$ and $46996167149/31717560000000$, respectively.
Sharpness for the restricted statistic need not imply sharpness for
a particular FDP exceedance event.

\section{Two processes and generalized means}\label{sec:means}

For $G_q(v)=(\sum_i v_i^q)^{1/q}$ put $c_{K,q}=c_K^{\joint}(G_q)$.
These are the statistics for means of order $-q$ of the reciprocals
(\TGD, Sections F.5--F.6). For $q>1$, He \cite{he} gives a computable
finite-$N$ approximation $D_N$ to the limiting constant. We give an
exact two-process formula and explicit bounds at $q=2$.

\begin{proposition}\label{prop:means}
For $1\le q<\infty$ let $f(s)=(1-s^q)^{1/q}$ on $[0,1]$. Then
\[
 c_{2,q}=\frac1{2t},\qquad
 \int_t^{f(t)}f(s)\,ds=t f(t),\qquad 0<t<2^{-1/q}.
\]
In particular $c_{2,1}=1+1/\sqrt2$ and $c_{2,2}=1/(2\sin\theta)$
where $\theta+\sin\theta\cos\theta=\pi/4$, $0<\theta<\pi/4$. Also
\[
                    1.3881114<\lim_{K\to\infty}c_{K,2}<1.773 .
\]
\end{proposition}

\begin{proof}
For $a,b\ge0$ with $a^q+b^q\le1$ let $D(a,b)=b f(b)-\int_a^{f(b)} f(s)\,ds$.
Since $f$ is an involution the interior partial derivatives are $f(a),f(b)$.
Thus $D$ is symmetric and $D(t,t)$ increases from negative to positive
up to the fixed point. This proves uniqueness. For $a,b\ge t$,
$D(a,b)=\int_t^a f+\int_t^b f\ge0$.

At unit scale replace each record below $t$ by $t$. As each advances spend
$-df(s)/f(t)$ up to first contact with $a^q+b^q=1$. Integration
by parts gives collection at least
\[
 \frac{-\int_t^a s\,df(s)-\int_t^b s\,df(s)}{f(t)}
        =2t-\frac{a f(a)+b f(b)-D(a,b)}{f(t)} .
\]
If the first label makes contact, $D=b f(b)$, so spending its
remaining $f(a)/f(t)$ at $a$ pays the remaining nominal deficit exactly.
An observed jump may earn more. Exchange labels
for the other case. Serialize jumps and integrate only to contact.
Interval masses and the contact price are Borel functions of the
observed records. Each charged price is covered by the observation.
The floor only enlarges the event. Reduced scaling as in
Section~\ref{sec:game} gives $c_{2,q}\le1/(2t)$.

Conversely, restrict to $a,b\ge t$ with $a^q+b^q\le1$.
Here $f(b)\ge a\ge t>0$ and $D(a,b)\ge0$, so
$H(a,b)=f(b)^{-1}\int_a^{f(b)}f(s)\,ds\le b$. Use
marks $A(a,b)=(a,H(a,b))$, $B(a,b)=(H(b,a),b)$. Both have scalar
product $a f(a)+b f(b)-D(a,b)$ with $(f(a),f(b))$. Subdivide from
$t$ to the fixed point and reflect by $f$, obtaining an invariant
grid of vanishing mesh $\eta$. Start at $A(t,t)=(t,t)$. At an
interior pair the next levels $a^+,b^+$ cannot pass the boundary.
From $A$ mix $A(a^+,b)$ and $B(a,b^+)$ to match the first mean,
possible since $H(b^+,a)\le a<a^+$. From $B$ match the second.
Stop at the boundary. Each advance records the new price, so the
records force $G_q\ge1$.

Against the parent's vector $(f(a),f(b))$, the first child's scalar product
increases by $\int_a^{a^+}(f(a)-f(s))\,ds$, between zero and
$(a^+-a)\omega_f(\eta)$ for the modulus of continuity $\omega_f$.
The second child satisfies the analogous bound. One coordinate
mean is exact and the other coefficient is at least $t$.
Thus the marks are coordinatewise submartingales, dominated by
the martingales of conditional terminal means. Summing conditional
excesses costs at most $2(f(t)-t)\omega_f(\eta)/t$ in extra root
sum, since total path length is at most $2(f(t)-t)$. Symmetrize,
scale and let $\eta\downarrow0$. The two special cases follow by
integration, using $t=\sin\theta$ for $q=2$.

Run the ladder until two survivors remain, then attach one independent
joint pair experiment starting at $K/2$ per survivor after
symmetrization. The eliminated records are $K/r$, $3\le r\le K$.
Thus $c_{K,2}^2\ge c_{2,2}^2+\sum_{r=3}^K r^{-2}$ in the mesh limit.
The limiting lower bound is $\sqrt{c_{2,2}^2+\pi^2/6-5/4}$.
The program checks $t<0.4039727534$ by the positive series for
$\arcsin t$ and rational bounds on $\pi$, giving the claimed decimal.

For the upper bound let $0<s<1$, $u=1-s$, and take a Borel integer
$n=n(s)\ge0$ with $sn$ bounded. Put
\[
 P_s(i)=
 \begin{cases}u^{n+1-i},&i\le n,\\ u+s(i-n),&i\ge n+1,\end{cases}
 \quad A=2\int_0^1u^{n+1}\,ds,\quad
 a^2=2\int_0^1(sn-u+3u^{n+1})\,ds .
\]
Then $\Delta P_s(i)\le s P_s(i)$ and $si\le sn-u+P_s(i)$ by
the supporting line through $n,n+1$. Integrate
$P_s(N_v(s/a))$ against $2\,ds$ and add a jump $2A$ at $1/a$
on first arrival. This is a rate-$a$ potential since $P_s(i)\le1+K$.
It starts at $A$ and reaches $3A$ if $G_2(v)\ge1$. Indeed on paths with
$\max_i v_i<1/a$ the layer integral
$2\int_0^1 s N_v(s/a)\,ds=a^2G_2(v)^2\ge a^2$, so the support
inequality suffices. Otherwise the automatic term and the initial
mass already give $3A$. Normalization by $3A$ gives $c_{K,2}\le3a/2$.

Increasing $n$ by one changes $sn-u+3u^{n+1}$ by
$s(1-3u^{n+1})$. Thus $n=\lfloor\log3/L\rfloor$ for $L=-\log u$
minimizes it. With $r=\log3/L-n$ the integrand inside
parentheses is $sn+u(e^{rL}-1)>0$ and at most
$s\log3/L\le(1-s/2)\log3$ by convexity and $L\ge2s/(2-s)$.
Use this estimate below $8749/10^5$, with $\log3<1099/1000$ by
the exponential series. On the successive intervals descending
from one take $n=0,\ldots,11$ with endpoints in units of $10^{-5}$
\[
 \begin{gathered}
 100000,\ 66667,\ 42265,\ 30664,\ 24016,\ 19726,\ 16732,\\
 14525,\ 12831,\ 11491,\ 10404,\ 9505,\ 8749 .
 \end{gathered}
\]
On each interval $[l,h]$ of constant $n$ the contribution to $a^2$ is
\[
 n(h^2-l^2)+(1-h)^2-(1-l)^2+
 \frac6{n+2}\big((1-l)^{n+2}-(1-h)^{n+2}\big).
\]
Summing these rationals with the small-interval bound gives
$9a^2<4(1773/1000)^2$. Finally random embedding by zero extension,
permutation and scaling by $K/m$ from $m$ labels makes $c_{K,2}$
nondecreasing. The uniform bound therefore applies to the limit.
\end{proof}

\section{Finite certificates in Lean 4}\label{sec:lean}

The library \path{lean4_simes/} in the code archive uses Lean 4.37.1 and
\texttt{Std}, without Mathlib. Its 186 declared theorems are
kernel checked, with no \texttt{sorry} or \texttt{native\_decide}.
The axiom audit uses only \texttt{propext}, \texttt{Classical.choice}
and \texttt{Quot.sound}.

\paragraph{Matching certificates.}
For $K=2,\ldots,6$ the library proves exact optimality in the
rational game by a forcing tree and a labeled rule with matching
cost and guarantee. It checks rational barycenters, running
maxima, prefix-dependent relabeling, individual budgets and the
arithmetic of uniform cyclic relabeling. At six the compressed
certificate has $3\,497$ nodes. Each edge pays the arriving
label's charge and funds the permuted child's required budgets
per unit of remaining deficit. The matching witnesses also
bound the real game by Section~\ref{sec:game}.

\paragraph{Admissibility and its statistical interpretation.}
The theorem \texttt{corrected\_simes} proves validity and maximality
by inclusion of interior rejection regions in the rational finite
tests \texttt{Merger.Passes} for $K=2,\ldots,6$. A competitor is a
rational-valued function on rational vectors, symmetric and
coordinatewise nondecreasing on the rational unit cube. If it passes
the tests and contains all corrected rejection regions at rational
levels in $(0,1)$, these regions coincide. Each test uses a finite
rational binary tree with axis leaves and rational parameters for
activation $a\in[0,1]$, scale $s>0$ and level $\alpha\in(0,1)$. It requires
$a\le\alpha$ if
\[
 as\sum_{j=0}^{K-1}v_{\rm root}(\operatorname{rot}_j i)\le K
 \quad\text{for every }i
\]
and every active path rejects for every cyclic rotation at inputs
$1/\max(1,s v_i^{\max})$. Here $\operatorname{rot}_j$ is cyclic shift
by $j$ and $v_i^{\max}$ is the path maximum. The tests are necessary
for statistical validity by the activation argument. Lean checks
the ordered splice for every rational labeled corner.

For the bridge to nonnegative real Borel mergers, a strict
improvement can only occur with all coordinates positive. Choose
a rational separating level and then a rational vector just below
the input still missed by corrected Simes, using its continuity.
The competitor still rejects by monotonicity. The rational splice
for that corner gives a cheaper tree. Scale by $K/(\alpha g_K)$
and choose a rational activation strictly above $\alpha$ satisfying
the displayed constraints. Symmetry gives rejection on all rotations.
This contradicts the necessary test without any continuity assumption
on the competitor. Real validity follows from Section~\ref{sec:game}.

\paragraph{The dimension step.}
The comparison \texttt{strict\_monotonicity\_step} assumes optima
in both dimensions and a stopped optimizer with a specified first
coordinate at least $1/K$ and positive sole-rank mass. Attainment,
selection at first entry and propagation of positive mass for all
$K$ are supplied by Section~\ref{sec:game} and
Proposition~\ref{prop:strict}.

\paragraph{Scope.}
The asymptotic bounds of Sections~\ref{sec:groups}--\ref{sec:lower}
and the value of $\kappa_7$ are outside the Lean development. The
library also contains auxiliary inequalities and finite results
that this paper does not use, and they are included in the count
of theorems.

\paragraph{Reproduction.}
The code archive accompanying this paper contains the program
\path{verify_paper1.py}, the scripts and tables it calls and the
Lean sources. In its directory \path{paper1_simes_asymptotics/} run
\texttt{python3 verify\_paper1.py} with assertions enabled. It checks numerical claims with integer and
rational arithmetic and saves \texttt{verify\_paper1.log}.
The finite checks of the active profile
illustrate the estimates. The bounds uniform in $K$ follow from
the proofs above. The Lean development builds separately.

{\setlength{\bibsep}{3pt plus 1pt}
\bibliographystyle{plainnat}
\bibliography{references}}
\end{document}